\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.85cm,bottom=2.85cm,left=3.05cm,right=3.05cm,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{infwarerr.sty}{}{\expandafter\def\csname ver@epstopdf-base.sty\endcsname{}}
\usepackage{amsmath,amsthm,array,tabularx,longtable,graphicx,url}
\usepackage{stix2}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 1pt}%
}
\makeatletter
\let\orig@itemize\itemize
\def\itemize{\orig@itemize\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}
\let\orig@enumerate\enumerate
\def\enumerate{\orig@enumerate\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}

\def\section{\@startsection{section}{1}%
  \z@{2.2\linespacing\@plus\linespacing}{1.0\linespacing}%
  {\normalfont\large\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{1.5\linespacing\@plus.5\linespacing}{0.55\linespacing}%
  {\normalfont\normalsize\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{1.1\linespacing\@plus.4\linespacing}{0.35\linespacing}%
  {\normalfont\normalsize\itshape}}

\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep10\p@\@plus3\p@\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\addvspace{6pt plus 2pt}%
}

\def\@settitle{\begin{center}\baselineskip17pt\Large\bfseries
  \@title\end{center}}
\def\@setauthors{\begin{center}\vspace{12pt}\normalsize\scshape
  Lucas Duchet-Annez\end{center}}
\makeatother

\newcommand{\toprule}{\noalign{\hrule height 0.9pt}\noalign{\vskip 4pt}}
\newcommand{\midrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.45pt}\noalign{\vskip 4pt}}
\newcommand{\bottomrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.9pt}}

\newcommand{\secguide}[1]{%
  \par\medskip\noindent{\small\emph{#1}}\par\bigskip\noindent\ignorespaces}

\newtheoremstyle{plainopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\itshape}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}
\newtheoremstyle{defopen}
  {12pt plus 3pt minus 2pt}
  {11pt plus 3pt minus 2pt}
  {\normalfont}
  {}
  {\bfseries}
  {.}
  {0.6em}
  {}

\theoremstyle{plainopen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{defopen}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{assumption}[theorem]{Standing Input}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}

\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Qb}{\overline{\mathbf Q}}
\newcommand{\Fb}{\overline{\mathbf F}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}

\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\sT}{\mathscr T}

\newcommand{\sfV}{\mathsf V}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\LC}{\operatorname{LC}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Comod}{\operatorname{Comod}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\FEt}{\mathrm{F\acute{E}t}}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\proet}{\mathrm{pro\acute{e}t}}
\newcommand{\lc}{\mathrm{lc}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\perf}{\mathrm{perf}}
\newcommand{\pre}{\mathrm{pre}}

\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\colim}{\operatorname*{colim}}

\begin{document}

\title[Arithmetic Realization in Rank Two on Simultaneous Lifts]{Arithmetic Realization in Rank Two on Simultaneous Lifts:\\
Direct Comparison, Definable Right Legs,\\
Pro-\'Etale Base Change, and Obstructions}

\author{Lucas Duchet-Annez}
\thanks{ORCID: \texttt{0009-0000-3038-308X}}
\date{December 2026}

\begin{abstract}
Let $C \to S = \Spec \Z[1/23]$ be a smooth projective curve with geometrically connected fibres and a section $o$, and let $R = \Z/23^\nu$ ($\nu \ge 1$) be a finite coefficient ring (compatible derived-complete $\Z_{23}$-systems and arbitrary finite moduli on rigidified relative Deligne--Mumford projections are treated separately). Within the relative whole-curve model for bounded rank-two modifications and arbitrary positive return lengths $d = \sum k_i > 0$, we study a direct arithmetic realization built on the site $\cE$ of simultaneous-lift rings via a two-sided derived bar $\cC(V)$ on ordinary probes and arithmetic spans.

We establish five main results and delineate their boundaries. First, on every pure positive slice $U_p$, $\cC(V)$ contracts representably to the full compact-support complex $R\pi_{p,k!}K|_{Z_{p,k}}$ in all degrees, compatible with unclosed level and lattice incidences and inverse window changes via common forward exponents. Second, in the largest ambient transfer category, the infinite prime coproduct $D_J = \coprod_{p \in J}\Spec \F_p$ splits $\cH^0\cC(\mathbf 1) \to j_* R$ onto arbitrary prime tuples. For \emph{finite} coefficient rings $R$, we develop two repairs: a geometric filtration $F_n\cC(V)$ with countable degree-zero unit scalars (characterized by continuous Frobenius class functions up to finite corrections conditionally on difference-field counting), and an unfiltered bar $\cC_{\mathrm f}(V)$ imposing definable right legs over the countable site $\cQ$ of finite formulas. Two proofs (via a countable homotopy colimit and \v{C}ech spectral sequences, and via well-ordered split covers) show that for every \emph{finite} ring $R$, $\cH^0\cC_{\mathrm f}(\mathbf 1)(S) \to \prod_{p \ne 23} R$ has countable image and all sheaf morphisms on $\cH^0\cC_{\mathrm f}$ for $P^d b = b$ induce only countably many simultaneous matrices on $\GL_2(\F_{p^d})$ (for complete $\Z_{23}$, constant tuples $(a,a,\dots)$ are already uncountable, though finite-length countability still obstructs product splittings compatible with reductions). Third, we prove the semilinear frame cocycle $g_{02} = g_{12} P^n(g_{01})$, the general slice-comodule equivalence $\Mod_R(\sT/D) \simeq \Comod_{R[D]}(\sT)$, and exact orbit-coalgebra recovery of the geometric turn on $M_{\bar b} \simeq V$ in toposes where the frame tower is a genuine locally nonempty torsor (pointed geometric positive charts, pure positive slices, and ordinary \'etale/pro-\'etale charts), noting that over $S$ on $\cE_{\et}$ the frame tower is only a pseudo-torsor with no local sections. Fourth, we prove sharp boundary obstructions: no constant arithmetic unit ($|\GL_2(\F_p)|$ at $p=7,11$), no continuous $\Pi$-action on every bare fixed fibre ($z^3+z^2-2z-1=0$, $h(z)=z^2-2$ at $p=2$, and over any $\Z[1/N]$), and an independent $B\mu_{23}$ calculation at height $22$ with vanishing mod-$23$ norm but $H_c^{-k} \ne 0$ for all $k \ge 1$. Fifth, we compare the ordinary \'etale realization $\cE_X(K)$ on $X_W$ with its pro-\'etale completion $\sfV_X(K) = j_* j^* \nu_Z^* \cE_X(K)$, proving unrestricted compact base change for $\sfV_X$ (recovering the Artin--Schreier vector $e_0$, obstructed on every quasi-compact small \'etale base) while noting that $\sfV_X$ kills direct $Z_\Q$-pullbacks and allows arbitrary prime families.

We make no claim of a general absolute period space, general reciprocity, or unrestricted weak closings, and we separate results proved in full from conditional inputs, same-model pre-repair reviews, unrefereed post-review repairs, and partial Rocq algebraic checks.
\end{abstract}

\maketitle

\vspace{-4pt}
\setcounter{tocdepth}{2}
{\small\linespread{1.03}\selectfont\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction, Exact Scope, and Verification Status}
\label{sec:intro}

\secguide{This section states the exact arithmetic realization problem in the relative whole-curve model, summarizes the five main theorems and obstructions established in the paper, places them relative to prior publications and primary literature, and records an explicit verification audit.}

\subsection{The problem and the main substantiated results}

In the function-field Langlands programme, moduli stacks of $\GL_2$-shtukas with bounded modifications carry partial Frobenius morphisms whose compactly supported cohomology realizes the action of independent copies of the Weil group of the curve. Over the integers, there is no global characteristic-zero Frobenius endomorphism on a scheme of finite type over $\Spec \Z[1/N]$ lifting the $p$-power Frobenius at infinitely many primes simultaneously. Previous work of the author~\cite{Duc26a,Duc26c,Duc26d} established sharp obstructions to naive absolute shtukas and to Frobenius transport on varying families, and developed a relative whole-curve framework using simultaneous-lift test rings, primitive witness descent, and framed finite observations.

The purpose of the present paper is to construct and analyze a \emph{direct arithmetic realization} for bounded rank-two modifications over a smooth projective pointed curve $C \to S = \Spec R_0$ ($R_0 = \Z[1/23]$, $\Pi = \pi_1^{\et}(S)$) with geometrically connected fibres and a cut section $o : S \to C$, with finite coefficients $R = \Z/23^\nu$ (and derived complete $\Z_{23}$, plus an arbitrary finite modulus $R = \Z/m\Z$ on rigidified relative Deligne--Mumford projections). Rather than postulating an ordinary lisse sheaf on $S$ or a universal absolute period space, the construction works in a specified coefficient theory built on the site $\cE$ of affine $R_0$-algebras $(A,s_A)$ satisfying the simultaneous lift congruences $s_A(a) \equiv a^p \pmod{pA}$ ($p \ne 23$), retaining both invertible lift tests and all ordinary $\F_p$-algebras together with their rational diagrams.

Five principal conclusions emerge, and their boundaries are equally central to the paper:

\begin{enumerate}
\item \textbf{Direct compact comparison on simultaneous lifts (Sections~\ref{sec:site}--\ref{sec:comparison}).} Using ordinary finite-presentation probes $\cB_U$, arithmetic spans $\cA_U$, and a two-sided derived bar $\cC(V) = a_{\et}(\cA_U(i_U(-),V_U) \otimes_{\cB_U}^{\mathbf L} c_U(-))$, every pure characteristic-$p$ slice sees $i_U$ as an equivalence. Consequently, $\cC(V)$ contracts representably on each positive slice to the full compact-support complex $R\pi_{p,k!}K|_{Z_{p,k}} \simeq Rt_!\gamma_k^* K_{\op}$ in all cohomological degrees, for arbitrary bounded modifications, arbitrary positive total return height $d = \sum k_i > 0$, and arbitrary constructible coefficients (Theorem~\ref{thm:direct-comparison}). Common forward exponents eliminate negative powers on nonperfect positive rings (Proposition~\ref{prop:forward-exponents}), and unclosed level and lattice incidences act directly as spans (Proposition~\ref{prop:level-lattice}).

\item \textbf{The arbitrary prime projector counterexample and two repairs (Section~\ref{sec:repairs}).} In the largest ambient transfer category of $\cA_U$, the infinite prime coproduct $D_J = \coprod_{p \in J} \Spec \F_p$ (with empty rational diagram) is an admissible apex and splits $\cH^0\cC(\mathbf 1) \to j_* R$ onto the full uncountable product $\prod_{p \ne 23} R$ (Proposition~\ref{prop:DJ-counterexample}). Neither rational detection nor finite-support arguments rule out this splitting. We present two repairs:
\begin{itemize}
\item \emph{Geometric filtration $F_n\cC(V)$ (Theorem~\ref{thm:geometric-filtration}):} Inside the ambient bar, for any \emph{finite} coefficient ring $R$, filtering degree-$n$ cohomology by classes arising from ordinary probes and finitely presented geometric spans retains the full truncation filtration on every positive slice while forcing global degree-zero unit scalars into a countable subgroup via ultrafilter naturality on products $\prod_i \Fb_{p_i}$ (Theorem~\ref{thm:ultrafilter-naturality}). Conditionally on Hrushovski's Frobenius theorem and boundary blow-up counting, the exact image is $\Cl_{\mathrm{cont}}(\Gal(\Qb/\Q), R) + \bigoplus_{p\ne 23} R$.
\item \emph{Definable right-leg bar $\cC_{\mathrm f}(V)$ (Theorem~\ref{thm:definable-bar}):} Imposing a single space-level condition on auxiliary right legs---representability of $E \times_{Y^\natural} D^\natural$ in the countable site $\cQ$ of finite difference-field formulas across all $\Fb_p$---excludes $D_J$ by quasi-compactness while preserving all finite probes, level and lattice incidences, and positive compact comparisons. For any \emph{finite} nonzero coefficient ring $R$, two independent proofs (via the countable homotopy colimit $B = \hocolim_{\cQ_{\mathrm b}} K(E)$ and \v{C}ech induction in Section~\ref{subsec:proof-A}, and via well-ordered split covers $\cQ'$ in Section~\ref{subsec:proof-B}) show that $\cH^0\cC_{\mathrm f}(\mathbf 1)(S) \to \prod_{p\ne 23} R$ has countable image on the \emph{unfiltered} bar, and that all sheaf morphisms on $\cH^0\cC_{\mathrm f}$ for $P^d b = b$ yield only countably many simultaneous matrices on $\GL_2(\F_{p^d})$ (Theorem~\ref{thm:matrix-countability}). (For complete $\Z_{23}$, the constant tuples $(a,a,\dots)$ are already uncountable; countability at finite length $\nu = 1$ nevertheless obstructs product splittings of the complete system compatible with reductions.)
\end{itemize}

\item \textbf{Framed arithmetic action, semilinear cocycle, and orbit coalgebra (Section~\ref{sec:framed}).} On framed observations $\cP$ over $\Pi^I$, raw mixed frame changes satisfy the twisted semilinear cocycle $g_{02} = g_{12} P^n(g_{01})$, whose untwisted version fails on swapped rational components (Proposition~\ref{prop:semilinear-cocycle}). Over $S$ on the equivariant \'etale site $\cE_{\et}$, $\cP$ is only a pseudo-torsor with no local sections (Remark~\ref{rem:pseudo-torsor-S}, obstructed by $\Spec(\Z[1/23][x]/(x^2-x+6))$). In any Grothendieck topos $\sT$ where $\cP \to Y$ is a genuine locally nonempty torsor (such as pointed geometric positive charts, ordinary pro-\'etale charts over $W^\circ$ or $U \subset X_W$, and unpointed ordinary \'etale charts where each finite stage $P_j$ is locally trivial), linearizing over the orbit coalgebra $H = R[\cP/\Lambda]$ gives an exact equivalence $\Mod_R(\sT/D) \simeq \Comod_{R[D]}(\sT)$ (Theorem~\ref{thm:orbit-coalgebra}) under which $M = R[\cP] \otimes_{R[\Lambda]}^{\mathbf L} V$ recovers $V \xrightarrow{\sim} M_{\bar b}$ with $(b^{-1} F_m b)([b]\otimes v) = [b]\otimes C_m v$, faithfully on nonzero positive cohomology (Proposition~\ref{prop:faithfulness}).

\item \textbf{Sharp boundary obstructions and infinitely many degrees (Section~\ref{sec:obstructions}).} We establish three concrete limits on what any realization can achieve:
\begin{itemize}
\item Full rational frames induce $|\GL_2(\F_7)| = 2016 \equiv 15 \pmod{23}$ and $|\GL_2(\F_{11})| = 13200 \equiv 21 \pmod{23}$, excluding a common constant arithmetic unit (Proposition~\ref{prop:constant-unit-obstruction}).
\item No continuous action of $\Pi = \pi_1^{\et}(\Spec \Z[1/23])$ on every bare fixed compact fibre can realize the geometric turn and commute with base-defined support endomorphisms: the closed three-direction support $z^3+z^2-2z-1=0$ with $h(z)=z^2-2$ at $p=2$ forces an impossible quotient $\Pi \twoheadrightarrow C_3$, and an analogous prime-$r$ obstruction holds over every finite localization $\Z[1/N]$ at every $p \nmid N$ (Theorem~\ref{thm:fixed-fibre-obstruction}).
\item On the trivial bundle stratum of $\PP^1$ at closing height $22$ with $\mu_{23}$-level, an independent periodic-resolution calculation yields $H_c^0 = R$, $H_c^{-(2i-1)} = R/23R$, $H_c^{-2i} = R[23]$ with Frobenius multiplier $p^i \bmod 23$ (Theorem~\ref{thm:bmu23}): at $\nu = 1$, the degree-zero norm is $23 = 0$ while infinitely many negative degrees remain nonzero.
\end{itemize}

\item \textbf{Ordinary \'etale realization versus pro-\'etale completion (Section~\ref{sec:ordinary-proetale}).} Passing to the arithmetic Cartier divisor $M = \Spec B/(T)$ and its tautological power scheme $W \to M$, we form an ordinary \'etale complex $\cE_X(K)$ on $X_W$ whose clopen prime pullbacks recover $S_p(k_p^* K)$ and whose characteristic-zero germs detect constructible inputs on finite-presentation $X/S$ (Theorem~\ref{thm:ordinary-realization}). However, small \'etale pullback fails base change at collisions: for the Artin--Schreier family $t^p - t = x$, any small \'etale section at $x=0$ over any quasi-compact $B/S$ meeting infinitely many primes is forced $\F_p$-invariant for all large $p$, missing the marked vector $e_0$ (Theorem~\ref{thm:AS-obstruction}). On the small pro-\'etale site, simultaneous weakly \'etale refinements over disjoint clopens prove exactness of $j_*$ and arbitrary base change $g^* j_* F \xrightarrow{\sim} j'_*(g')^* F$ (Theorem~\ref{thm:proetale-bc}). Consequently, the pro-\'etale completion $\sfV_X(K) = j_* j^* \nu_Z^* \cE_X(K)$ commutes with \emph{arbitrary} parameter pullbacks and recovers $e_0$ (Theorem~\ref{thm:proetale-completion}), at the explicit cost that $\sfV_X$ vanishes upon direct pro-\'etale restriction to $Z_\Q$ and lives in a completed category equivalent to $\prod_p \cD_{\et}^{\lc}(Z_p, R)$ that permits arbitrary unrelated prime families.
\end{enumerate}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,192)(0,0)
  \put(0,0){\includegraphics{figures/fig1_architecture.pdf}}
  \put(59,137){\makebox(0,0){\scriptsize\bfseries Relative Inputs}}
  \put(59,112){\makebox(0,0){\scriptsize $C \to S = \Spec \Z[1/23]$}}
  \put(59,98){\makebox(0,0){\scriptsize cut $o$, $\GL_2$ bounds}}
  \put(59,84){\makebox(0,0){\scriptsize lift site $\cE$: $s(a)\equiv a^p$}}
  \put(59,70){\makebox(0,0){\scriptsize $R=\Z/23^\nu$ (or $\Z_{23}$)}}
  \put(208,165){\makebox(0,0){\scriptsize\bfseries Direct Bar $\cC_{\mathrm f}(V)$}}
  \put(208,143){\makebox(0,0){\scriptsize definable right legs ($\cQ$)}}
  \put(208,130){\makebox(0,0){\scriptsize countable $\cH^0\cC_{\mathrm f}(\mathbf 1)(S)$}}
  \put(208,118){\makebox(0,0){\scriptsize excludes $D_J$; full $S_p$}}
  \put(208,70){\makebox(0,0){\scriptsize\bfseries Ambient Bar $\cC$ \& $F_n\cC$}}
  \put(208,49){\makebox(0,0){\scriptsize $D_J$ splits $\cH^0\cC(\mathbf 1)\to j_*R$}}
  \put(208,36){\makebox(0,0){\scriptsize $F_0$: $\Cl_{\mathrm{cont}}+\bigoplus R$}}
  \put(356,165){\makebox(0,0){\scriptsize\bfseries Ordinary $\cE_X(K)$}}
  \put(356,143){\makebox(0,0){\scriptsize on $X_W$ ($W \to M$)}}
  \put(356,130){\makebox(0,0){\scriptsize detects f.p.\ $X/S$}}
  \put(356,118){\makebox(0,0){\scriptsize fails AS base change}}
  \put(356,70){\makebox(0,0){\scriptsize\bfseries Pro-\'Etale $\sfV_X(K)$}}
  \put(356,49){\makebox(0,0){\scriptsize $j_*j^*\nu_Z^*\cE_X$: full b.c.}}
  \put(356,36){\makebox(0,0){\scriptsize kills $Z_\Q$; $\prod_p$ arbitrary}}
  \put(226,96){\makebox(0,0){\tiny $\cC_{\mathrm f}\to\cC$}}
  \put(288,153){\makebox(0,0){\tiny $D_{X_W}$}}
  \put(380,96){\makebox(0,0){\tiny $j_*j^*\nu_Z^*$}}
  \put(148,5){\makebox(0,0){\tiny\itshape Common arithmetic origin (before localization / completion)}}
  \put(352,5){\makebox(0,0){\tiny\itshape Ordinary vs.\ completed schemes}}
\end{picture}
\caption{Architecture of the rank-two arithmetic realization. The common arithmetic constraint on prime scalars lives in the direct definable-bar complex $\cC_{\mathrm f}(V)$ (and at step zero of the geometric filtration $F_n\cC(V)$). Passing to the ambient bar $\cC(V)$ admits the prime-coproduct splitting $D_J$, and passing to the pro-\'etale completion $\sfV_X(K) = j_* j^* \nu_Z^* \cE_X(K)$ gains unrestricted compact base change while allowing arbitrary prime families in the completed target category.}
\label{fig:architecture}
\end{figure}

Figure~\ref{fig:architecture} summarizes the separation between the four regimes studied in this paper. Keeping these four constructions distinct prevents conflating the common arithmetic origin (proved in $\cC_{\mathrm f}$ and $F_0\cC$) with the base-change flexibility of the completed pro-\'etale target ($\sfV_X$).

\subsection{Relationship to prior publications and primary literature}

This manuscript builds on, and is strictly distinct from, four earlier papers of the author:
\begin{itemize}
\item \cite{Duc26a} establishes obstructions to naive absolute shtukas over $\Z[1/S]$ and introduces ringed-topos substitutes;
\item \cite{Duc26b} studies the gluing of Nygaard-filtered prismatizations over $\Z[1/N]$;
\item \cite{Duc26c} proves primitive witness descent, relative Cartier modifications, and linear Frobenius on ordered rank-two planes;
\item \cite{Duc26d} analyzes fourth-order rank-two modifications and the limits of Frobenius transport on varying Legendre families.
\end{itemize}
Here, the relative whole-curve geometric infrastructure of~\cite{Duc26c} is treated as a stated standing input (Section~\ref{subsec:standing-inputs}), and the new content is the full derived compact-support realization on simultaneous lifts, the arbitrary prime projector counterexample and its two repairs (geometric filtration and definable right-leg bar), the orbit-coalgebra framed action, the bare fixed-fibre and $B\mu_{23}$ obstructions, and the ordinary versus pro-\'etale base-change dichotomy.

Our technical foundations draw directly on the primary literature: enhanced six-functor calculus and compact base change for Artin stacks from Liu--Zheng~\cite{LZ12} (Theorem~0.1.1, Corollaries~0.1.2--0.1.3, and Theorem~6.2.13); the pro-\'etale topology and left-completed derived categories from Bhatt--Scholze~\cite{BS15} (Propositions~5.2.6 and 5.3.2, Remark~5.2.8); perfect prisms from Bhatt--Scholze~\cite{BS22}; arc-descent for constructible complexes from Bhatt--Mathew~\cite{BM21} (Theorem~5.13); $v$-/submersion descent for left-completed \'etale categories from Hansen--Scholze~\cite{HS23} (Theorem~5.7); difference-field counting from Hrushovski~\cite{Hru04}; arithmetic cohomological dimension from Milne~\cite{Mil06}; periodic group resolutions from Brown~\cite{Bro82}; and scheme-theoretic foundations from the Stacks Project~\cite{Stacks}.

\subsection{Verification status, epistemic boundaries, and explicit non-claims}
\label{subsec:verification-status}

To avoid any overstatement, we state the epistemic status of every component of this paper explicitly.

\begin{enumerate}
\item \textbf{Same-model pre-repair reviews.} An earlier version of the rank-two realization program (preceding the prime-projector counterexample and the repairs of Section~\ref{sec:repairs}) was subjected to four separate read-only reviews conducted by the same language model (GPT-6.3 Astra). Those reviews uncovered the arbitrary prime projector splitting in the ambient transfer category, the necessity of the semilinear transport factor $P^n(g_{01})$ on general mixed rings, a gap in an earlier termwise coevaluation argument for tensor labels, and a missing finite-presentation hypothesis in horizontal detection. They are internal model audits, not external peer refereeing.
\item \textbf{Post-review repairs lack independent referee certification.} Both repairs in Section~\ref{sec:repairs}---the geometric filtration $F_n\cC$ and, in particular, the definable right-leg bar $\cC_{\mathrm f}$ with its two higher-bar proofs---were developed \emph{after} those four reviews and have no independent referee certification and no formal mechanization.
\item \textbf{Partial Rocq checks only.} Ten Rocq~9.3.1 files (summarized in Section~\ref{sec:formal-gaps}, Table~\ref{tab:rocq-scope}) check selected algebraic and set-theoretic steps (such as semilinear frame composition, ultrafilter finite-dependence under axiomatized hypotheses, ordinary-category bar contraction, orbit recovery before linearization, and Cartier quotient congruences) under universally quantified hypotheses. They do \emph{not} formalize the lift site, enhanced $\infty$-categorical six-functor calculus, derived tensor products, compact comparisons, or pro-\'etale descent. Accordingly, \emph{neither the main realization theorem nor its repairs are presented as formally verified or independently certified}.
\item \textbf{Explicit non-claims.} This paper does \emph{not} construct an intrinsic absolute period space, does \emph{not} prove general global Langlands reciprocity, does \emph{not} solve the realization problem for unrestricted weak closings (e.g.\ arbitrary non-bounded or non-representable modifications), and does \emph{not} claim that the pro-\'etale completed category or arbitrary further localizations preserve the countability constraint of $\cC_{\mathrm f}$.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Epistemic and verification status of the principal components in this paper.}
\label{tab:status}
{\footnotesize
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{3.3cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Component} & \textbf{Status in this paper} & \textbf{Dependencies and limitations} \\
\midrule
Relative whole-curve inputs (Standing Input~\ref{ass:relative}) & Imported / stated axiomatically & Draws on~\cite{Duc26c} and accompanying relative constructions; not reproved from scratch here. \\
\noalign{\vskip 3pt}
Direct bar $\cC(V)$, positive contraction, forward exponents (\S\ref{sec:site}--\ref{sec:comparison}) & Proved in full (research proof) & Relies on Liu--Zheng~\cite{LZ12} six-functor calculus on Artin stacks; reviewed through pre-repair stage by GPT-6.3 Astra. \\
\noalign{\vskip 3pt}
$D_J$ counterexample (\S\ref{subsec:DJ}) & Proved unconditionally & Elementary sheaf coproduct on $\cE$; self-contained. \\
\noalign{\vskip 3pt}
Geometric filtration $F_n\cC$ and countability (\S\ref{subsec:geometric-filtration}) & Proved in full; exact $\Cl_{\mathrm{cont}}$ image conditional & Countability/nonsplitting self-contained via ultrafilters; exact class-function image relies on Hrushovski~\cite{Hru04} and blow-up counting. Unrefereed post-review repair. \\
\noalign{\vskip 3pt}
Definable right-leg bar $\cC_{\mathrm f}$, Proofs A \& B, $\GL_2$ matrices (\S\ref{subsec:definable-bar}--\ref{subsec:proof-B}) & Research proofs in full (unrefereed) & Post-review repair; enhanced bar/pairing coherences and well-ordered split covers not independently refereed or formalized in Rocq. \\
\noalign{\vskip 3pt}
Framed action, semilinear cocycle, orbit coalgebra (\S\ref{sec:framed}) & Proved in full (restricted to genuine-torsor toposes) & Algebraic identities checked in Rocq (\texttt{MixedFrames.v}, \texttt{FrameAction.v}); $\cP$ is only a pseudo-torsor on $\cE_{\et}$ over $S$ (Remark~\ref{rem:pseudo-torsor-S}), so descent recovery applies on pointed positive, ordinary \'etale, and pro-\'etale charts. \\
\noalign{\vskip 3pt}
Unit, bare fixed-fibre, and $B\mu_{23}$ obstructions (\S\ref{sec:obstructions}) & Proved unconditionally & Self-contained arithmetic and homological proofs; numerical congruences independently verified. \\
\noalign{\vskip 3pt}
Ordinary $\cE_X$, AS obstruction, pro-\'etale $\sfV_X$ (\S\ref{sec:ordinary-proetale}) & Proved in full (research proof) & Uses~\cite{BS15,HS23,Stacks}; $\sfV_X$ kills $Z_\Q$ and allows arbitrary prime families in its abstract target category. \\
\noalign{\vskip 3pt}
Connected covers $\pi_1^s(Y_I)\cong\Pi^I$, end charts, spherical/ES (\S\ref{sec:supporting}) & Scope summary / conditional & Stated with exact hypotheses and caveats; full proofs live in companion chapters and rely on the mixed compact comparison. \\
\bottomrule
\end{tabularx}}
\end{table}

Table~\ref{tab:status} serves as an index to the exact level of substantiation for every section that follows.

\section{Relative Whole-Curve Inputs and the Direct Lift Site}
\label{sec:site}

\secguide{We specify the standing geometric inputs inherited from the relative whole-curve model, define the simultaneous-lift site $\cE$ carrying both invertible lifts and all positive-characteristic algebras, record the mandatory rational diagrams, and construct the two-sided derived bar $\cC(V)$.}

\subsection{Bounded rank-two inputs and coefficient hypotheses}
\label{subsec:standing-inputs}

Throughout the paper, fix the arithmetic base
\[
  S = \Spec R_0, \qquad R_0 = \Z[1/N],
\]
with default choice $N = 23$ (so $\Pi = \pi_1^{\et}(S)$ admits the unramified $S_3$-cover given by the splitting field of $x^3 - x - 1$ of discriminant $-23$, as well as the cyclotomic tower $\Q(\zeta_{23^\nu})$). Let $\pi_C : C \to S$ be a smooth projective curve with geometrically connected fibres and a fixed section $o : S \to C$ (the \emph{cut}).

\begin{assumption}[Coefficient and prime regimes]
\label{ass:coeffs}
We distinguish three coefficient regimes and keep them separated throughout:
\begin{enumerate}
\item \emph{Invertible finite torsion (primary regime):} $R = \Z/\ell^\nu\Z$ with $\ell \mid N$ and $\nu \ge 1$; for $N = 23$, $R = \Z/23^\nu\Z$.
\item \emph{Complete $\ell$-adic coefficients:} $\Lambda = \Z_\ell$ (primarily $\Z_{23}$), realized via derived complete systems of compatible reductions over $R_\nu = \Z/\ell^\nu\Z$.
\item \emph{Arbitrary finite modulus on rigidified relative Deligne--Mumford projections:} $R = \Z/m\Z$ ($m \ge 1$, possibly divisible by residue characteristics $p \nmid N$), restricted to projections whose relative fibres are Deligne--Mumford (obtained by rigidifying bundle automorphisms at a level or using scheme charts). Smooth trace, projective-line degree, integral fusion, and tower descent statements are \emph{not} claimed in regime~(3) when $p \mid m$.
\end{enumerate}
\end{assumption}

\begin{assumption}[Relative whole-curve geometric inputs]
\label{ass:relative}
We take as given the bounded relative rank-two modification geometry on $C \to S$ (established in the relative whole-curve setting of~\cite{Duc26c}):
\begin{enumerate}
\item \emph{Bounded modifications:} Finite label sets $I$, finite bounded chains of rank-two vector bundle modifications along moving positions (away from the cut $o$ for level structures), with arbitrary finite degree/pole bounds and arbitrary positive total return lengths $d = \sum_{i \in \Z/r\Z} k_i > 0$. On finite-presentation charts fixing the outer bundles, modification chains are representable by finite-presentation algebraic spaces (since an automorphism fixing the initial bundle is the identity off the graphs, hence everywhere by regularity on locally free $\Hom$ sheaves).
\item \emph{Unclosed diagrams:} For each cyclic block $i \in \Z/r\Z$, finite-presentation Artin stacks of bounded rank-two bundles $B_i$ and modification correspondences $B_i \xleftarrow{a_i} D_i \xrightarrow{b_i} B_{i+1}$, equipped with actual bounded constructible \'etale $R$-complexes $K$ and coefficient morphisms on the unclosed independent products, before any Frobenius matching is imposed.
\item \emph{Finite cap observations:} The finite \'etale covers of $S$ (equivalently $\Fin(\Pi)$) supply labelled frame torsors on the cut germ, with independent copies $\Pi^I$ for separated slots and diagonal restriction along $\Pi^{I_0} \to \Pi^I$ for repeated blocks $I \to I_0$.
\item \emph{Compact-support six-functor calculus:} On every positive-characteristic base $U_p$, the enhanced compact-support formalism of Liu--Zheng~\cite{LZ12} (Theorem~0.1.1, Corollaries~0.1.2--0.1.3) supplies $R\pi_!$, compact base change, projection formula, and K\"unneth maps on finite-presentation Artin stacks with torsion coefficients.
\end{enumerate}
\end{assumption}

\subsection{The simultaneous lift site $\cE$ and rational diagrams}
\label{subsec:lift-site}

\begin{definition}[The lift site $\cE$]
\label{def:lift-site}
Let $\cE$ be the category opposite to the category of pairs $(A, s_A)$ where $A$ is an $R_0$-algebra and $s_A : A \to A$ is an $R_0$-algebra endomorphism satisfying the simultaneous lift congruences
\begin{equation}
  s_A(a) \equiv a^p \pmod{pA} \qquad \text{for every prime } p \nmid N \text{ and every } a \in A,
  \label{eq:lift-congruence}
\end{equation}
subject to the dichotomy that \emph{either}:
\begin{enumerate}
\item[(a)] $s_A$ is an automorphism of $A$ (an \emph{invertible lift test}), \emph{or}
\item[(b)] $A$ is an $\F_p$-algebra for some prime $p \nmid N$, in which case~\eqref{eq:lift-congruence} forces $s_A = \Fr_p$ (a \emph{pure positive test}).
\end{enumerate}
Morphisms in $\cE$ correspond to $R_0$-algebra homomorphisms intertwining the endomorphisms $s_A$. Note that classes~(a) and~(b) intersect precisely in the perfect $\F_p$-algebras, and that $S = (\Spec R_0, \id)$ and every rational affine with identity lift belong to~(a).
\end{definition}

Fibre products exist in $\cE$: if either factor is a pure positive test over $\F_p$, then the tensor product is either zero or an $\F_p$-algebra with forced Frobenius; if both are invertible lift tests over an invertible base, the tensor product of automorphisms is an automorphism preserving~\eqref{eq:lift-congruence}.

We equip $\cE$ with the \emph{equivariant \'etale pretopology}: covering families are finite families $\{V_i \to U\}$ in $\cE$ whose underlying scheme morphisms are \'etale and jointly surjective. Crucially, if $U \in \cE$ is a pure characteristic-$p$ test, then every affine scheme morphism $V \to U$ is automatically a morphism of $\F_p$-algebras and intertwines $\Fr_p$; hence the slice $\cE/U$ is \emph{identical} to the ordinary big affine \'etale site of $U_p$.

For any ordinary $S$-stack $X$, write $\widehat X(A, s_A) = X(A)$ for its restriction to $\cE$. It carries the natural shift operator
\begin{equation}
  P_X(x) = s_A^* x,
  \label{eq:shift-operator}
\end{equation}
which commutes with all ordinary morphisms and base changes. On invertible lift tests, $P_X$ is an automorphism; on pure characteristic-$p$ tests, $P_X$ is the absolute $p$-power Frobenius on the parameter ring $A$ (acting on coefficients of an $A$-bundle, not raising curve coordinates to powers).

To prevent descent from collapsing rational information when a lift permutes ordinary components, every arithmetic projection retains an ordinary rational diagram.

\begin{definition}[Rational diagrams and cartesian coefficients]
\label{def:rational-diagram}
An \emph{arithmetic projection} $\mathcal X \to U$ over $U \in \cE$ consists of a stack $\mathcal X$ on $\cE/U$, an ordinary stack $X_\eta$ on affine schemes over $U_\Q$, and a natural comparison morphism
\begin{equation}
  \mathcal X(V) \longrightarrow X_\eta(V_\Q) \qquad (V \in \cE/U),
  \label{eq:rational-diagram}
\end{equation}
generated by two rules and finite limits, coproducts, and equations among them:
\begin{enumerate}
\item For an ordinary probe $T \to U$, take $X_\eta = T_\Q$ with ordinary restriction.
\item For an open variable $X$ of the lift problem, take $X_\eta = \prod_{j \in \Z} X^{(j)}_{U_\Q}$ (the bi-infinite product of rational translates with shift) and send $x \in X(V)$ to $((s_V^j)^* x|_{V_\Q})_{j \in \Z}$, which is well-defined because $V_\Q \ne \emptyset$ implies $V$ is invertible.
\end{enumerate}
A \emph{cartesian \'etale $R$-coefficient} $L$ on $\mathcal X$ assigns an \'etale $R$-complex $L_x \in D_{\et}(V, R)$ to every $x \in \mathcal X(V)$ with coherent pullback equivalences along morphisms in $\cE/U$, together with a cartesian coefficient $L_\eta$ on $X_\eta$ coherently identified with $L|_{V_\Q}$ along~\eqref{eq:rational-diagram}.
\end{definition}

\begin{remark}[Rational double-cover diagnostic]
\label{rem:double-cover}
Retaining~\eqref{eq:rational-diagram} is essential. Consider a rational double cover $V = \Spec(\Q \times \Q)$ with $s_V$ swapping the two factors. Neither individual factor admits a nonempty equivariant test over $V$, yet both are genuine ordinary probes over $V_\Q$. Without~\eqref{eq:rational-diagram}, the bar relation moving an ordinary component insertion onto the arithmetic side would annihilate the unit on $V$.
\end{remark}

\begin{lemma}[Gluing and topological invariance on $\cE$]
\label{lem:gluing-top-inv}
A morphism $f : \mathcal X \to \mathcal Y$ of arithmetic projections over $U \in \cE$ that is an equivalence on invertible lift tests and on rational diagrams, and a representable finite universal homeomorphism on every ordinary positive slice, induces an equivalence on categories of cartesian \'etale $R$-coefficients (including their derived mapping complexes).
\end{lemma}

\begin{proof}
Every morphism in $\cE$ from a nonperfect positive test $W$ to an invertible test $V$ factors canonically through the reduction $V_p$, which is perfect, and every morphism from an invertible test to a nonperfect positive test has pure positive source. Thus the overlap between invertible tests and pure positive slices is controlled canonically by perfect positive reductions. On invertible tests and rational diagrams, $f^*$ is an equivalence by hypothesis; on pure positive slices, $f^*$ is an equivalence by topological invariance of the \'etale topos~\cite[Tag~04DY]{Stacks} and descent on affine charts. The two inverses agree on the perfect intersection because both invert the same pullback functor there.
\end{proof}

\subsection{Ordinary probes, arithmetic spans, and the two-sided derived bar}
\label{subsec:direct-bar}

Fix an affine test $U \in \cE$ and work within fixed Grothendieck universes.

\begin{definition}[Probe and arithmetic span categories]
\label{def:span-categories}
\leavevmode
\begin{enumerate}
\item The \emph{ordinary probe category} $\cB_U$ has as objects pairs $(T \to U, L)$ where $T \to U$ is a finite-presentation algebraic space or Artin stack over $U$ (satisfying the compact-support hypotheses of Standing Input~\ref{ass:relative}) whose rational fibre $T_\Q \to U_\Q$ is a separated algebraic space, and $L$ is a bounded constructible \'etale $R$-complex on $T$. Morphism complexes are generated by spans
\[
  T \xleftarrow{\,l\,} H \xrightarrow{\,r\,} T', \qquad \beta : l^* L \longrightarrow r^* L',
\]
where $l$ is representable proper and $r$ is representable finite and \'etale-locally a finite disjoint union of finite universal homeomorphisms onto $T'$ (allowing empty sums, clopen insertions, finite \'etale maps, and finite universal homeomorphisms), modulo refinements by finite universal homeomorphisms that are isomorphisms on invertible tests and rational diagrams and by clopen decompositions stable under base change to $\cE$. The \emph{ordinary probe functor} is the compact-support complex
\begin{equation}
  c_U(T, L) = R\Gamma(U, R\pi_{T!} L),
  \label{eq:probe-functor}
\end{equation}
on which a span acts by proper pullback along $l$, $\beta$, and finite summation (inverting pullback via topological invariance on universal homeomorphisms) along $r$.
\item The \emph{ambient arithmetic span category} $\cA_U$ has as objects arithmetic projections $V = (\mathcal X \to U, L)$ whose restriction to every ordinary positive slice $U_p$ is a finite-presentation geometric projection in $\cB_{U_p}$. Its spans are diagrams
\begin{equation}
  \mathcal X \xleftarrow{\,u\,} \mathcal D \xrightarrow{\,v\,} \mathcal Y,
  \qquad \alpha : u^* L \longrightarrow v^* L',
  \label{eq:arithmetic-span}
\end{equation}
such that on every positive slice $(u_p, v_p)$ satisfies the ordinary span conditions of~(1), and on rational diagrams $v_\eta : D_\eta \to Y_\eta$ is representable, separated, and of finite type. Refinements onto clopen summands that are equivalences on invertible tests and rational diagrams and finite universal homeomorphisms on positive slices are inverted in the homotopy colimit defining $\cA_U(V, V')$ using Lemma~\ref{lem:gluing-top-inv} and extension by zero. Composition is fibre product of apices and composition of pulled-back coefficient maps.
\end{enumerate}
\end{definition}

Restriction defines an enriched functor $i_U : \cB_U \to \cA_U$ sending an ordinary probe $(T, L)$ to its points on $\cE/U$ with rational diagram $T_\Q$.

\begin{definition}[Two-sided derived bar realization]
\label{def:bar-realization}
For an arithmetic projection $V = (\mathcal X \to S, L)$, define the presheaf of $R$-complexes on $\cE$ by the two-sided derived bar construction (coend)
\begin{equation}
  \cC_{\pre}(V)(U) = \cA_U(i_U(-), V_U) \otimes_{\cB_U}^{\mathbf L} c_U(-),
  \qquad
  \cC(V) = a_{\et}\bigl(\cC_{\pre}(V)\bigr),
  \label{eq:direct-bar}
\end{equation}
where $a_{\et}$ denotes sheafification for the equivariant \'etale topology on $\cE$. Postcomposition in $\cA_U$ makes $\cC(-)$ functorial for all arithmetic spans~\eqref{eq:arithmetic-span}. The \emph{arithmetic unit} $\mathbf 1 = (S \xrightarrow{\id} S, R)$ carries a distinguished global class $1 \in \cH^0\cC(\mathbf 1)(S)$ represented in bar degree $0$ by the identity probe and identity span.
\end{definition}

\section{Direct Compact Comparison, Forward Exponents, and Unclosed Operations}
\label{sec:comparison}

\secguide{We prove that on every pure positive slice the direct bar contracts representably to the full compact-support complex of the matched modification stack in all degrees, verify survival of the unit over $\Q$, eliminate negative powers on nonperfect rings via common forward exponents, and construct unclosed level and lattice spans.}

\subsection{Pure positive contraction and compact comparison}

Let $B_i \xleftarrow{a_i} D_i \xrightarrow{b_i} B_{i+1}$ ($i \in \Z/r\Z$) be the bounded unclosed rank-two modification blocks of Standing Input~\ref{ass:relative}, with projection $f$ to independent endpoint bundles and moving positions, and let $K_{\op} = Rf_! K$ be the unclosed compact kernel. Given nonnegative return heights $k = (k_i)_{i \in \Z/r\Z}$ with $d = \sum_i k_i > 0$, define the matched stack $X[k]$ on $\cE$ by imposing endpoint isomorphisms
\begin{equation}
  \lambda_i : b_{i-1}(d_{i-1}) \xrightarrow{\,\sim\,} P^{k_i} a_i(d_i) \qquad (i \in \Z/r\Z),
  \label{eq:matching}
\end{equation}
formed as a stack fibre product over the graph of~\eqref{eq:shift-operator} (retaining the isomorphisms $\lambda_i$ as data, not merely equality of isomorphism classes). Let $\gamma_k$ insert each bundle $E_i$ in the input slot and $P^{k_i} E_i$ in the preceding output slot, and let $t$ forget the bundle variables to the remaining position parameters.

\begin{theorem}[Direct compact comparison]
\label{thm:direct-comparison}
Under Standing Inputs~\ref{ass:coeffs} and~\ref{ass:relative}, for every prime $p \nmid N$ and every pure characteristic-$p$ test $U \in \cE$:
\begin{enumerate}
\item The functor $i_U : \cB_U \to \cA_U$ is an equivalence of enriched categories, and the augmentation of the two-sided bar induces a canonical equivalence of complexes of \'etale $R$-sheaves on $U_p$:
\begin{equation}
  \cC(V)|_{U_p} \xrightarrow{\,\sim\,} R\pi_{V_p!} L_{V_p},
  \label{eq:positive-contraction}
\end{equation}
natural in all arithmetic spans and compatible with external tensor products.
\item Applied to the matched projection $X[k]$ over moving position parameters $Z_{p,k}$, the restriction~\eqref{eq:positive-contraction} computes the full compact-support complex in all cohomological degrees:
\begin{equation}
  \cC(X[k], K)|_{Z_{p,k}} \;\simeq\; R\pi_{p,k!} K|_{Z_{p,k}} \;\simeq\; Rt_! \gamma_k^* K_{\op}.
  \label{eq:compact-comparison}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because $U$ is a pure characteristic-$p$ test, every object of $\cE/U$ is an affine $\F_p$-scheme with forced Frobenius $\Fr_p$, and the rational diagram~\eqref{eq:rational-diagram} is vacuous. Hence $\cB_U$ and $\cA_U$ have the same objects, spans, cartesian coefficients, and permitted refinements, so $i_U$ is an equivalence. Consequently, $\cC_{\pre}(V)(U)$ is the representable two-sided bar construction. Appending $(V_U, \id_{V_U})$ to a bar string furnishes an extra degeneracy contracting the simplicial bar onto $c_U(V_U) = R\Gamma(U, R\pi_{V_p!} L_{V_p})$. Since the pure characteristic-$p$ slice is closed under all incoming tests and equivariant \'etale covers, restriction commutes with $a_{\et}$, and $R\pi_{V_p!} L_{V_p}$ already satisfies \'etale descent, giving~\eqref{eq:positive-contraction}.

For~(2), on every characteristic-$p$ test the congruence~\eqref{eq:lift-congruence} makes~\eqref{eq:matching} the usual Frobenius graph condition on the bundle endpoints. The projection from $X[k]_p$ to $Z_{p,k}$ factors as the base change of $f$ along $\gamma_k$ followed by $t$. Applying~\eqref{eq:positive-contraction}, compact base change~\cite[Theorem~0.1.1, Corollaries~0.1.2--0.1.3]{LZ12}, and functoriality of compact pushforward yields~\eqref{eq:compact-comparison} as an equivalence of complexes before passing to cohomology.
\end{proof}

\subsection{Rational unit retraction}

Although we will see in Section~\ref{subsec:DJ} that rational detection alone does not block arbitrary prime projectors in the ambient bar $\cC(\mathbf 1)$, it guarantees that the global unit class $1 \in \cH^0\cC(\mathbf 1)(S)$ never vanishes after any equivariant \'etale cover.

\begin{proposition}[Rational unit retraction]
\label{prop:rational-retraction}
There is a natural homomorphism of sheaves on $\cE$,
\[
  \rho : \cH^0\cC(\mathbf 1) \longrightarrow \bigl(U \longmapsto \Map(|U_\Q|, R)\bigr),
\]
sending the global unit class $1$ to the constant function $1$ on $|U_\Q|$.
\end{proposition}

\begin{proof}
Fix $U \in \cE$ and an ordinary geometric point $x : \Spec \Omega \to U_\Q$ (not required to be lift-invariant). For any probe $(T, L) \in \cB_U$ and arithmetic span $i_U T \xleftarrow{u} \mathcal D \xrightarrow{v} \mathbf 1$ with coefficient arrow $\alpha : u^* L \to R$, the rational fibre $D_x$ of $D_\eta$ over $x$ is a separated finite-type algebraic space over $\Omega$ by Definition~\ref{def:span-categories}(2). Let $D_x^{(0)}$ be the finite set of underlying geometric points of the zero-dimensional connected components of $D_x$. Because $T_x$ is separated over $\Omega$, the map $y \to T_x$ for each $y \in D_x^{(0)}$ is proper. Restricting $c_U(T, L)$ to $T_x$ by compact base change, pulling back properly to each $y \in D_x^{(0)}$, applying $\alpha$, and summing over $D_x^{(0)}$ yields a pairing $M_{\mathcal D}(L) \otimes_R^{\mathbf L} c_U(T, L) \to R$.

Precomposing with an ordinary span $T_0 \xleftarrow{l} H \xrightarrow{r} T$ pulls back the finite right leg $r$ over $D_x$. Since $r$ is finite and \'etale-locally a disjoint union of finite universal homeomorphisms, the zero-dimensional connected components of $(D \times_T H)_x$ are precisely the sheets lying over $D_x^{(0)}$. Proper base change and the finite counit (which counts each universal homeomorphism sheet with multiplicity $1$) match this sum with the action of $(l, r)$ on $c_U$, while allowed refinements act as isomorphisms on rational diagrams. Hence the pairing descends to the derived bar $\cC_{\pre}(\mathbf 1)(U) \to R$, is independent of the choice of algebraically closed extension $\Omega$, and sends $1$ to $1$. Finally, $U \mapsto \Map(|U_\Q|, R)$ is a sheaf for the equivariant \'etale topology (as covers are jointly surjective and nonempty fibre products over common subfields admit geometric points), so the presheaf map factors through $\cH^0\cC(\mathbf 1)$.
\end{proof}

\subsection{Common forward exponents and inverse window changes}

On invertible lift tests, a window shift $m = (m_i) \in \Z^r$ acts on the matching~\eqref{eq:matching} as a literal isomorphism:
\begin{equation}
  d_i' = P^{m_i} d_i, \qquad k_i' = k_i + m_{i-1} - m_i, \qquad \lambda_i' = P^{m_{i-1}} \lambda_i.
  \label{eq:window-change}
\end{equation}
Because $\cE$ contains nonperfect $\F_p$-algebras where $P$ is not invertible, passing from~\eqref{eq:window-change} to equivalences in $\cC$ requires a criterion avoiding negative powers on integration variables.

\begin{proposition}[Common forward exponents]
\label{prop:forward-exponents}
Let $U \in \cE$ be an invertible affine parameter test with arguments $y$ and time-index vector $n = (n_i) \in \Z^r$ specifying the evaluation time of the coefficient $K$ on each block. For any integer $M \ge 0$ with $n_i + M \ge 0$ for all $i$, define the presentation $(P_U^{-M} y, k, K((P^{n_i+M} d_i)_i))$, which applies negative powers only to the invertible base parameter $y$. Then:
\begin{enumerate}
\item Every forward change $h = (h_i)$ with $h_i \ge 0$ mapping nonnegative heights $k$ to nonnegative $k'$ induces a morphism of matched stacks that is an isomorphism on invertible tests and rational diagrams and a representable finite universal homeomorphism on every positive slice.
\item Its two graph spans act inversely in $\cA_U$, making the presentation canonically independent of $M$ and endowing the family with coherent equivalences $C_m$ for all $m \in \Z^r$ (including negative shifts and signed height vectors with $d = \sum k_i > 0$).
\end{enumerate}
\end{proposition}

\begin{proof}
First verify that on a positive slice $U_p$, the matched stack $X[k]_p$ is a finite-presentation Deligne--Mumford stack over $Z_{p,k}$. Indeed, a square-zero infinitesimal automorphism of a tuple of bundles becomes the identity under any positive Frobenius power; since $d = \sum k_i > 0$, some edge $i$ has $k_i > 0$, forcing the output automorphism at $i-1$ to be trivial by~\eqref{eq:matching}. Across a bounded modification, an automorphism trivial at one end is trivial off the graphs, hence everywhere by regularity, and propagating around the cycle forces triviality on every block. Thus the diagonal of $X[k]_p$ is unramified.

Now let $u : X \to Y$ be the map on positive slices induced by a forward vector $h = (h_i)$ with $h_i \ge 0$. Choose $e \ge \max_i h_i$, and let $v : Y \to X^{(p^e)}$ be the complementary forward map with exponents $e - h_i \ge 0$. By~\eqref{eq:window-change},
\[
  v \circ u = F^e_{X/U_p}, \qquad u^{(p^e)} \circ v = F^e_{Y/U_p}.
\]
Because $X$ and $Y$ are finite-presentation Deligne--Mumford stacks over $U_p$, their $e$-fold relative Frobenii are representable finite universal homeomorphisms (checked on an \'etale atlas, where relative Frobenius of an \'etale map is an isomorphism). Hence $u$ and $v$ have trivial kernels on stabilizers (so are representable), have separated diagonals (as first factors of separated composites with representable second factor), are finite (by closed graph over the target of $v$ and finiteness of $vu$), are universally injective (from $vu$), and are universally surjective (from $u^{(p^e)} v$ and universal surjectivity of base Frobenius). Thus $u$ is a representable finite universal homeomorphism, proving~(1).

For~(2), by Lemma~\ref{lem:gluing-top-inv} the coefficient pullback along a comparison $u$ is an equivalence; the composites of the two graph spans of $u$ refine to the identity via the diagonal and via $u$ itself. Given $m \in \Z^r$ with $y' = P^m y$ and $n' = n - m$, pick $N \ge 0$ for the target and $M \ge 0$ large enough that $h_i = m_i + M - N \ge 0$. Then $h_i + (n_i' + N) = n_i + M$, so the forward map $h$ transports $(P_U^{-M} y, k)$ to $(P_U^{-N} y', k')$ while preserving the evaluated open tuple. Filteredness of sufficiently large common offsets $(M, N)$ yields associativity and the coherent cocycle for all $m \in \Z^r$; signed heights $k$ with $\sum k_i = d > 0$ normalize to $(d, 0, \dots, 0)$ via $m_0 = 0$, $m_i = \sum_{1 \le j \le i} k_j$.
\end{proof}

\subsection{Unclosed level and lattice incidences}

Let $D \subset C$ be a finite locally free divisor disjoint from the modification graphs, and let $c : E|_D \xrightarrow{\sim} (P^d E)|_D$ be an arbitrary local jet isomorphism (for an unclosed chain, $c = u a$ where $a$ is the chain composite and $u$ is a free endpoint isomorphism).

\begin{proposition}[Level and lattice spans on $\cE$]
\label{prop:level-lattice}
\leavevmode
\begin{enumerate}
\item The space of jet bases $v$ of $E|_D$ satisfying the mixed equation
\begin{equation}
  P^d v = c v
  \label{eq:level-equation}
\end{equation}
defines an admissible arithmetic span~\eqref{eq:arithmetic-span} in both directions. On rational diagrams, the projection is a $d$-fold product of basis schemes (representable separated of finite type). On every positive slice $U_p$, it is representable finite \'etale of rank $|\GL_2(\OO(D_{\F_q}))|$ ($q = p^d$).
\item For a bounded local lattice interval $w^m \Lambda \subset L \subset w^{-m} \Lambda$ away from the graphs, the incidence $P^d L = c L$ defines an admissible arithmetic span in both directions, finite \'etale on every positive slice and representable separated of finite type on rational diagrams. Its fibre products compute the integral Hecke composition law at away places.
\end{enumerate}
\end{proposition}

\begin{proof}
On rational diagrams,~\eqref{eq:level-equation} reads $v_{j+d} = c_j v_j$ for all $j \in \Z$; invertibility of $c_j$ makes the first $d$ bases $(v_0, \dots, v_{d-1})$ free and determines all remaining $v_j$ uniquely, giving a $d$-fold product of basis schemes. On a positive slice over $\F_p$, choose a local basis of $E|_D$ and an $\F_p$-basis of $\OO(D)$; equation~\eqref{eq:level-equation} becomes the monic system $x^{[q]} = A x$ ($q = p^d$) with invertible matrix $A$. Monic reduction yields a finite free algebra with Jacobian $-A$ (hence finite \'etale), and the determinant equation $h(v)^q = h(c) h(v)$ cuts out the invertible locus as the clopen factor $h(v)^{q-1} = h(c)$, whose rank on the geometrically connected universal open for $c$ equals the value at $c = \id$, namely $|\GL_2(\OO(D_{\F_q}))|$.

For~(2), on rational diagrams $L_{j+d} = c_j L_j$ again leaves $d$ free flag choices. On a positive slice, trivializing $c$ over the finite \'etale cover~(1) reduces $P^d L = c L$ to the fixed scheme of $F^d$ on a finite-type $\F_p$-flag scheme, which in affine coordinates is cut out by $x^q = x$ and is therefore finite \'etale; descent along~(1) proves finite \'etaleness of the projection, and replacing the bundle by $L$ gives the symmetric second projection.
\end{proof}

\section{The Arbitrary Prime Projector Counterexample and Two Repairs}
\label{sec:repairs}

\secguide{We exhibit the prime-coproduct counterexample showing that the ambient transfer category splits onto arbitrary prime tuples, and we develop two repairs: the geometric filtration $F_n\cC$ (with ultrafilter finite-formula naturality) and the unfiltered definable right-leg bar $\cC_{\mathrm f}$ (with two independent proofs of countability and a matrix-entry theorem on $\GL_2(\F_{p^d})$).}

\subsection{The splitting counterexample in the ambient bar}
\label{subsec:DJ}

Let $j : \cE_{\mathrm{pos}} \hookrightarrow \cE$ denote the open subtopos formed by the union of all pure characteristic-$p$ slices ($p \nmid N$). On $\cE_{\mathrm{pos}}$, the restriction of the arithmetic unit $\mathbf 1$ has cohomology sheaf $R$ in degree $0$, and $(j_* R)(S) = \prod_{p \nmid N} R$ is uncountable (since $|R| \ge 2$).

\begin{proposition}[Arbitrary prime projector splitting]
\label{prop:DJ-counterexample}
In the ambient span category $\cA_U$ of Definition~\ref{def:span-categories}(2), the canonical restriction morphism
\begin{equation}
  \cH^0\cC(\mathbf 1) \longrightarrow j_* R
  \label{eq:ambient-split}
\end{equation}
is split surjective as a map of sheaves of $R$-modules on $\cE$. In particular, every sequence $(a_p)_{p \nmid N} \in \prod_{p \nmid N} R$ arises as the residue tuple of a global section of $\cH^0\cC(\mathbf 1)(S)$.
\end{proposition}

\begin{proof}
For any subset $J$ of primes $p \nmid N$, let
\[
  D_J = \coprod_{p \in J} \Spec \F_p \longrightarrow \mathbf 1
\]
be the sheaf coproduct on $\cE$ equipped with the \emph{empty} rational diagram. On any pure characteristic-$p$ slice, $D_J$ restricts to the identity of $\Spec \F_p$ if $p \in J$ and to $\emptyset$ if $p \notin J$; on rational diagrams both legs are the empty map, which is representable separated of finite type. Hence $\mathbf 1 \leftarrow D_J \to \mathbf 1$ is an admissible span in $\cA_S$, inducing an idempotent endomorphism $e_J$ with $e_J e_K = e_{J \cap K}$ whose residue at $p$ is $1_J(p)$.

More generally, over any $U \in \cE$, a section $(a_p)_{p \nmid N} \in (j_* R)(U) = \prod_{p \nmid N} H^0(U_p, R)$ defines a cartesian coefficient endomorphism of $R$ on $D_{\mathrm{all}} \times U$ by gluing $a_p$ on the disjoint summand $U_p$. Inserting this span in bar degree $0$ after the identity probe and its unit section $1$ defines a presheaf map $j_* R \to \cH^0\cC_{\pre}(\mathbf 1)$ compatible with restriction. After sheafification and positive contraction~\eqref{eq:positive-contraction}, the value on each positive slice $U_p$ is precisely $a_p$, splitting~\eqref{eq:ambient-split}. Note that the rational retraction $\rho$ of Proposition~\ref{prop:rational-retraction} annihilates every $D_J$ because $(D_J)_\eta = \emptyset$; thus survival of $1$ under $\rho$ does not obstruct this splitting.
\end{proof}

\subsection{Repair I: Geometric filtration and ultrafilter naturality}
\label{subsec:geometric-filtration}

The counterexample $D_J$ exploits the freedom to take infinite coproducts of pure-positive subterminals as apices. Our first repair retains the ambient bar $\cC(V)$ but records the subsheaf generated by finitely presented geometric spans.

Call a span $\mathcal X \xleftarrow{u} \mathcal D \xrightarrow{v} \mathcal Y$ in $\cA_U$ \emph{finitely geometrically presented} if $\mathcal D$ is generated from finite-presentation ordinary diagrams (bounded bundle and modification charts, flags, levels, lattices, ordinary probes, and their integer translates) by finite sums, fibre products, base changes, products, equivariant \'etale descent, and finite chart/quotient presentations whose geometric positive points are covered by finitely many charts $T$ of tuples solving finite systems of polynomial equations and invertibilities in integer translates, with equality of represented classes given by a fixed first-order formula (e.g.\ isomorphism variables). No formula presentation is imposed on the cartesian coefficient arrows $\alpha$.

\begin{theorem}[Ultrafilter finite-formula naturality]
\label{thm:ultrafilter-naturality}
Let $\mathcal D$ carry a chart $T$ of tuples satisfying a finite list of polynomial equations (with inverse coordinates for open conditions) in integer translates over $S$, functorially on all invertible lift rings. Let $c$ be any natural observation assigning to each point of $\mathcal D$ over an affine test $(A, s_A)$ a locally constant function on $\Spec A$ valued in a finite set $B$. Then on all field points $(K, s_K)$ of $T$ (including all geometric residue fields $K_p = \Fb_p$ with $s = \Fr_p$), the value of $c$ is given uniformly by a single finite Boolean combination of polynomial equalities in integer translates of the coordinates, with no exceptional primes.
\end{theorem}

\begin{proof}
Pull $c$ back to $T$. For any set of field points $\{x_i \in T(K_i)\}_{i \in I}$ (allowing both characteristics $0$ and $p \nmid N$ with invertible lifts), the product ring $A = \prod_{i \in I} K_i$ with coordinatewise shift $s((a_i)) = (s_{K_i}(a_i))$ satisfies~\eqref{eq:lift-congruence}: for each prime $p \nmid N$, $A/pA$ is the product over factors of characteristic $p$, where $s$ is $\Fr_p$. Since inverse coordinates are included, $x = (x_i) \in T(A)$. For any ultrafilter $\mathcal U$ on $I$, the ultraproduct $K_{\mathcal U} = A/\mathcal U$ is a field with invertible lift satisfying~\eqref{eq:lift-congruence}, and the quotient $A \to K_{\mathcal U}$ is a morphism in $\cE$. A locally constant $B$-valued function on $\Spec A$ corresponds to a finite partition of $1$ by orthogonal idempotents (indicators of subsets of $I$), so naturality yields
\[
  c(x_{\mathcal U}) = b \iff \{i \in I : c(x_i) = b\} \in \mathcal U.
\]

Second, the truth values of all polynomial equalities in the integer translates of a tuple $x \in T(K)$ determine the kernel of evaluation from the polynomial ring in labelled translates, hence determine up to unique isomorphism the difference subfield $F(x) \subset K$ generated by the coordinates of $x$ and all their integer translates. In characteristic $p$, $F(x)$ is perfect because $s^{-1}$ is included; in characteristic $0$,~\eqref{eq:lift-congruence} is vacuous. Thus $F(x)$ is itself an invertible lift test in $\cE$ with $x \in T(F(x))$. By naturality along $F(x) \hookrightarrow K$, two tuples agreeing on all polynomial equalities in translates must have the same value of $c$.

Finally, if no finite list of polynomial equations determined $c$, then for every finite list $L$ there would exist a pair $(x_L, y_L)$ agreeing on $L$ with $c(x_L) \ne c(y_L)$. Extending the finite-intersection family of conditions ``agrees on $L$'' to an ultrafilter $\mathcal U$ on such pairs and projecting to the two coordinates gives two ultraproduct tuples $x_{\mathcal U}, y_{\mathcal U}$ agreeing on \emph{every} polynomial equality in translates, yet satisfying $c(x_{\mathcal U}) \ne c(y_{\mathcal U})$ (since $B \times B \setminus \Delta_B$ is finite), a contradiction. Since generated difference subfields form a set, the finite list works across all fields.
\end{proof}

\begin{lemma}[Rigidity of equivariant \'etale covers of $S$]
\label{lem:rigidity-etale-S}
Every nonempty affine equivariant \'etale test $U \to S$ in $\cE$ is a finite disjoint union of nonempty Zariski opens of $S$ equipped with the identity lift.
\end{lemma}

\begin{proof}
Flatness excludes nonempty pure-positive components. Since $U \to S$ is affine \'etale of finite presentation, $U$ becomes finite \'etale over some dense open $S' \subset S$, where $s_U$ acts as a deck automorphism. At every prime $p \in S'$,~\eqref{eq:lift-congruence} forces $s_U$ to match the Frobenius permutation on the geometric sheets; at a completely split prime this permutation is trivial, so $s_U = \id$ on sheets, and hence by Chebotarev density every conjugacy class in the finite monodromy group is trivial. Thus $U_\Q$ is a finite disjoint union of copies of $\Spec \Q$. Since $U$ is regular and noetherian, its finitely many connected components are clopen, each with coordinate ring a finitely generated $\Z$-subalgebra of $\Q$ containing $R_0$, hence a localization at finitely many primes by B\'ezout's identity, with $s_U = \id$ by density.
\end{proof}

Now define, for any projection $V$, the subsheaf $E^n(V) \subset \cH^n\cC(V)$ generated by bar-degree-$0$ classes $(z, \alpha)$ where $z \in H^a c_U(T, L)$ is a compact class on an ordinary probe and $\alpha : u^* L \to v^* L_V[b]$ ($a+b = n$) is an arbitrary cartesian coefficient arrow on a finitely geometrically presented span $i_U T \xleftarrow{u} \mathcal D \xrightarrow{v} V_U$. Set
\begin{equation}
  F_n\cC(V) = \tau_{\le n}\cC(V) \times_{\cH^n\cC(V)[-n]} E^n(V)[-n].
  \label{eq:geometric-filtration}
\end{equation}

\begin{theorem}[Geometric filtration and nonsplitting at step zero]
\label{thm:geometric-filtration}
Let $R$ be a finite nonzero coefficient ring (such as $R = \Z/\ell^\nu\Z$).
\begin{enumerate}
\item On every pure positive slice, $j^* E^n(V) = j^* \cH^n\cC(V)$, so $j^* F_n\cC(V) \simeq \tau_{\le n} j^*\cC(V)$ and $\colim_n F_n\cC(V) \simeq \cC(V)$.
\item \emph{(Unconditional countability and nonsplitting.)} The restriction map
\begin{equation}
  \cH^0 F_0\cC(\mathbf 1)(S) \longrightarrow \prod_{p \nmid N} R
  \label{eq:F0-restriction}
\end{equation}
has countable image containing $(1)_{p \nmid N}$. Consequently, $\cH^0 F_0\cC(\mathbf 1) \to j_* R$ admits no section, and every endomorphism of the filtered unit acting by scalars on positive fibres yields a countable-family scalar sequence. (Countability requires $R$ to be finite: for complete $\Z_{23}$, the constant tuples $(a, a, \dots)$ with $a \in \Z_{23}$ are already uncountable, though finite-length countability at $\nu = 1$ still excludes product splittings of the complete system compatible with reductions.)
\item \emph{(Conditional exact image.)} Conditionally on difference-field quotient counting via Hrushovski's Frobenius theorem~\cite{Hru04} and resolution of boundary intersections with Frobenius graphs over $\Q$, the image of~\eqref{eq:F0-restriction} is precisely
\begin{equation}
  \left\{ \bigl(f(\Fr_p) + a_p\bigr)_{p \nmid N} : f \in \Cl_{\mathrm{cont}}(\Gal(\Qb/\Q), R),\; a \in \bigoplus_{p \nmid N} R \right\}.
  \label{eq:exact-scalar-ring}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), on a pure positive test $U_p$, $V_{U_p}$ is itself an ordinary probe; inserting $(V_{U_p}, \id)$ in bar degree $0$ realizes every cohomology class locally, so $j^* E^n = j^* \cH^n\cC$. Since $F_n\cC(V)$ has cohomology $E^n(V)$ in degree $n$ and $\cH^i\cC(V)$ for $i < n$, exactness of filtered colimits and $j^*$ gives both equivalences.

For~(2), let $x \in \cH^0 F_0\cC(\mathbf 1)(S) = E^0(\mathbf 1)(S)$. By Lemma~\ref{lem:rigidity-etale-S}, after replacing $S$ by a nonempty Zariski open $U \subset S$ (omitting only finitely many primes), $x$ is represented globally by a finite sum of generators $(z, \alpha)$ with $z \in H^a c_U(T, L)$ and $\alpha : u^* L \to R[b]$ ($a + b = 0$) on finitely geometrically presented spans. For each probe $T$, its rational fibre $T_\Q$ is a separated algebraic space; choosing a quasi-compact smooth atlas $A \to T$, the map $A \times_T A \to A \times_U A$ is a closed immersion over $U_\Q$, hence a closed immersion over a smaller nonempty open of $U$ by the limit lemma~\cite[Tag~0850]{Stacks}, making $T$ a separated algebraic space~\cite[Tag~03YR]{Stacks}.

Forgetting supports gives $R_U \to R\pi_{T!} L[a] \to R\pi_{T*} L[a]$, hence by adjunction a map $R_T \to L[a]$ on $T$. Pulling back along $u$ and composing with $\alpha[a]$ produces a cartesian endomorphism of $R$ on $\mathcal D$, i.e.\ a locally constant $R$-valued weight on every affine point of $\mathcal D$. At any geometric positive point over $p \in U$, separation of $T$ makes the map from each finite sheet of $\mathcal D_p$ to $T_p$ proper; forgetting supports is an isomorphism on the sheet and commutes with proper restriction and compact base change, so the residue of $(z, \alpha)$ at $p$ equals the sum of this weight over the finite geometric set of classes of $\mathcal D_p$. By Theorem~\ref{thm:ultrafilter-naturality}, the weight on each chart is given by a finite Boolean combination of polynomial equalities in translates. There are only countably many finite lists of chart equations, equivalence formulas, weight formulas over localizations of $\Z$, and finitely supported corrections, proving countability of the image of~\eqref{eq:F0-restriction}. Since $\prod_{p \nmid N} R$ is uncountable, no section exists.

For~(3), applying difference-field elimination of imaginaries and Hrushovski's Frobenius theorem~\cite{Hru04} reduces counting classes of each fixed weight to counting finite tuples solving polynomial-Frobenius equations, which by compactification and boundary blow-ups over $\Q$ expresses the counts via Frobenius traces on smooth projective cohomology, giving containment in~\eqref{eq:exact-scalar-ring}. Conversely, for any finite Galois cover $T_0 \to U$ with group $G$ and $g \in G$, the quotient $\{b \in \widehat T_0 : P b = b g\}/Z_G(g)$ is a finitely geometrically presented span whose fibre at $p \in U$ has cardinality $1$ if $\Fr_p \in [g]$ and $0$ otherwise; together with single-prime apices $\Spec \F_p$, these realize every element of~\eqref{eq:exact-scalar-ring}.
\end{proof}

\begin{remark}[Scope of Repair I]
The filtration $F_n\cC$ is extra structure on the uncontracted ambient bar: we do not assert that $F_n$ is exact on distinguished triangles, that arbitrary formal inverses in subsequent localizations preserve $F_n$, or that a completed object alone remembers $F_n$. To exclude arbitrary prime splittings on the \emph{unfiltered} direct complex itself, we turn to Repair II.
\end{remark}

\subsection{Repair II: The definable right-leg bar $\cC_{\mathrm f}$}
\label{subsec:definable-bar}

Fix $S = \Spec \Z[1/N]$ and a finite nonzero ring $R$. We now define a space-level condition on the right legs of arithmetic spans~\eqref{eq:arithmetic-span}, independent of coefficients and placing no uniform cardinality bound as $p$ varies.

\begin{definition}[Site of finite difference-field formulas $\cQ$]
\label{def:definable-site}
Consider the first-order language $\mathcal L_N$ of rings augmented by a unary function symbol $s$, its inverse $s^{-1}$, and constants from $\Z[1/N]$, interpreted across all algebraically closed fields $K_p = \Fb_p$ ($p \nmid N$) with $s(x) = x^p$. Let $\cQ$ be the countable site whose objects are finite tagged unions and definable quotients of $\mathcal L_N$-definable sets (interpreted simultaneously in all $K_p$), whose morphisms are functions with definable graphs (identified if equal in every $K_p$), and whose covering families are finite families jointly surjective in every $K_p$. Write $E_p$ for the interpretation of $E \in \cQ$ in $K_p$, and set $\sT = \Sh(\cQ)$.
\end{definition}

Because finite limits, images, complements, and quotient descent along definable overlap equivalence relations exist inside $\cQ$, the site $\cQ$ is subcanonical and its representables satisfy effective descent for finite covers. For each $E \in \cQ$, let
\begin{equation}
  A_E = \{\text{definable functions } E \longrightarrow K\} \;\hookrightarrow\; \prod_{p \nmid N,\; x \in E_p} K_p
  \label{eq:definable-ring}
\end{equation}
be the ring of definable functions to the field sort, with pointwise ring operations and shifts $s, s^{-1}$.

\begin{lemma}[Lift rings and sheafification on $\cQ$]
\label{lem:AE-properties}
\leavevmode
\begin{enumerate}
\item For every $E \in \cQ$, $(A_E, s)$ is an invertible lift test in $\cE$.
\item For any arithmetic space $\mathcal D$ on $\cE$, let $\mathcal D^\natural = a_{\cQ}(E \mapsto \mathcal D(A_E))$ (stackification for groupoids). Then $\mathcal D \mapsto \mathcal D^\natural$ preserves finite limits and respects equivariant \'etale covers of $\cE$.
\item For each $E \in \cQ$, sending a finite-presentation affine \'etale chart over $A_E$ to its family of $K_p$-solutions over $x \in E_p$ defines a morphism of topoi
\begin{equation}
  t_E : \sT / E \longrightarrow (\Spec A_E)_{\et},
  \label{eq:tE}
\end{equation}
compatible with $E' \to E$ and recovering the geometric point $K_p$ at $x \in E_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), $s$ is invertible on $A_E$ because $s^{-1}$ belongs to $\mathcal L_N$. For any prime $\ell \nmid N$ and $a \in A_E$, the function $s(a) - a^\ell$ vanishes identically on the definable characteristic-$\ell$ part of $E$; defining $b \in A_E$ to be $(s(a) - a^\ell)/\ell$ where $\operatorname{char} \ne \ell$ and $0$ where $\operatorname{char} = \ell$ yields a definable function with $\ell b = s(a) - a^\ell$ in every $K_p$, verifying~\eqref{eq:lift-congruence}.

For~(2), let $\{V_j \to \Spec A_E\}$ be an equivariant \'etale cover in $\cE$, with each $V_j = \Spec B_j$ of finite presentation over $A_E$. Taking all $K_p$-solutions of the defining equations of $B_j$ over $x \in E_p$ defines a finite jointly surjective cover $\{E_j \to E\}$ in $\cQ$, and the coordinate functions yield ring maps $B_j \to A_{E_j}$. Crucially, each map $B_j \to A_{E_j}$ is automatically equivariant for the lifts: since $A_{E_j} \hookrightarrow \prod_{p, y} K_p$, it suffices to check equivariance after projection to each $K_p$, where $p = 0$ and the lift congruence~\eqref{eq:lift-congruence} on $B_j$ forces $s_{B_j}(b) \equiv b^p \pmod{p B_j}$, so every ring map $B_j \to K_p$ intertwines $s_{B_j}$ with $\Fr_p$. Thus presheaf restriction followed by $a_{\cQ}$ inverts equivariant \'etale covers.

For~(3), finite-presentation affine \'etale charts over $A_E$ have defining coefficients in $A_E$, so their field-point families are representable in $\cQ/E$, preserving finite limits and covers; the morphism $t_E$ follows by~\cite[Tag~00X0]{Stacks}.
\end{proof}

\begin{definition}[Definable right-leg span category $\cA_U^{\mathrm f}$ and direct bar $\cC_{\mathrm f}$]
\label{def:Cf}
Let $\cA_U^{\mathrm f} \subset \cA_U$ be the subcategory retaining all objects, all cartesian coefficient complexes, and all spans $\mathcal X \xleftarrow{u} \mathcal D \xrightarrow{v} \mathcal Y$ of Definition~\ref{def:span-categories}(2) satisfying the single additional condition:
\begin{equation}
  \text{for every } E \in \cQ \text{ and } E \longrightarrow \mathcal Y^\natural, \qquad
  E \times_{\mathcal Y^\natural} \mathcal D^\natural \text{ is representable in } \cQ.
  \label{eq:definable-right-leg}
\end{equation}
Define the \emph{definable-bar realization} by
\begin{equation}
  \cC_{\mathrm f}(V) = a_{\et}\Bigl(U \longmapsto \cA_U^{\mathrm f}(i_U(-), V_U) \otimes_{\cB_U}^{\mathbf L} c_U(-)\Bigr).
  \label{eq:Cf-bar}
\end{equation}
\end{definition}

\begin{proposition}[Closure properties and exclusion of $D_J$]
\label{prop:Cf-scope}
\leavevmode
\begin{enumerate}
\item Condition~\eqref{eq:definable-right-leg} is stable under arbitrary base change, composition of spans, products, finite coproducts, clopen restrictions, and covering descent.
\item Every ordinary finite probe right leg (including on arbitrary pure positive bases), every finitely presented bounded bundle/modification/flag chart, every level equation~\eqref{eq:level-equation} and lattice incidence of Proposition~\ref{prop:level-lattice}, and every forward comparison of Proposition~\ref{prop:forward-exponents} satisfies~\eqref{eq:definable-right-leg}.
\item If $J$ is an infinite set of primes, then the prime coproduct $D_J = \coprod_{p \in J} \Spec \F_p \to \mathbf 1$ of Proposition~\ref{prop:DJ-counterexample} \emph{fails}~\eqref{eq:definable-right-leg}.
\item The canonical map $\cC_{\mathrm f}(V) \to \cC(V)$ is an equivalence on every pure positive slice $U_p$, recovering the full compact comparison~\eqref{eq:compact-comparison}.
\end{enumerate}
\end{proposition}

\begin{proof}
Stability~(1) follows from preservation of finite limits by $(-)^\natural$, representability of complemented subobjects in $\cQ$ (via maps to the two-point set), and effective descent of representables in $\cQ$. For~(2), a finite-presentation finite right leg over $A_E$ is cut out by finite polynomial equations over $A_E$, giving a definable set over $E$; similarly, bounded bundle/flag charts, jet bases $P^d v = c v$, and lattice intervals $P^d L = c L$ are defined by finite polynomial-shift systems over $A_E$ modulo definable isomorphism relations (with unique isomorphisms on the fibres of the right leg checked on the positive fields, where $A_E \hookrightarrow \prod K_p$ is injective, so stackification is a definable quotient in $\cQ$). Forward comparisons are equivalences on invertible tests, hence equivalences on $(-)^\natural$ by Lemma~\ref{lem:AE-properties}(1).

For~(3), $D_J^\natural$ is the coproduct in $\sT$ of the subterminals $\{p = 0\}$ for $p \in J$. If $D_J^\natural$ were representable by some $E \in \cQ$, the family $\{\{p = 0\} \hookrightarrow E\}_{p \in J}$ would be jointly surjective in every $K_q$, hence a cover in $\cQ$, which by definition admits a finite subcover---contradicting nonemptiness of $E_q$ for any $q \in J$ outside that finite subset. For~(4), on any pure positive test $U_p$, every ordinary right leg satisfies~\eqref{eq:definable-right-leg} by~(2), so $\cB_{U_p} \to \cA_{U_p}^{\mathrm f}$ is still an equivalence and the representable bar contraction of Theorem~\ref{thm:direct-comparison} applies verbatim.
\end{proof}

\begin{theorem}[Unfiltered nonsplitting on $\cC_{\mathrm f}$]
\label{thm:definable-bar}
Let $S = \Spec \Z[1/N]$ and let $R$ be a finite nonzero ring. Then the restriction homomorphism
\begin{equation}
  \cH^0\cC_{\mathrm f}(\mathbf 1)(S) \longrightarrow \prod_{p \nmid N} R
  \label{eq:Cf-restriction}
\end{equation}
has countable image (and similarly over every nonempty arithmetic open $U \subset S$). In particular, $\cH^0\cC_{\mathrm f}(\mathbf 1) \to j_* R$ does not split, and all endomorphisms of $\cC_{\mathrm f}(\mathbf 1)$ acting by scalars on positive fibres produce only countably many scalar sequences.
\end{theorem}

\begin{remark}[Epistemic note on the proofs of Theorem~\ref{thm:definable-bar}]
As flagged in Table~\ref{tab:status}, Theorem~\ref{thm:definable-bar} and Theorem~\ref{thm:matrix-countability} below constitute a post-review repair developed after the four same-model reviews and have not been independently refereed or mechanized in Rocq. We give \emph{both} proofs in full detail so that every enhanced pairing and coherence step can be inspected directly.
\end{remark}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,198)(0,0)
  \put(0,0){\includegraphics{figures/fig2_counterexample_repair.pdf}}
  \put(99,180){\makebox(0,0){\scriptsize\bfseries Ambient Bar $\cC(\mathbf 1)$ (Unrestricted)}}
  \put(99,154){\makebox(0,0){\tiny $D_J = \coprod_{p \in J}\Spec \F_p$ (empty $D_\eta$)}}
  \put(36,118){\makebox(0,0){\tiny $\Q$}}
  \put(68,118){\makebox(0,0){\tiny $p_1$}}
  \put(92,118){\makebox(0,0){\tiny $p_2$}}
  \put(116,118){\makebox(0,0){\tiny $p_3$}}
  \put(140,118){\makebox(0,0){\tiny $p_4$}}
  \put(162,118){\makebox(0,0){\tiny $\cdots$}}
  \put(99,87){\makebox(0,0){\scriptsize $\mathbf 1 \leftarrow D_{\mathrm{all}}\times U \to \mathbf 1$, $(a_p)_p$}}
  \put(99,39){\makebox(0,0){\scriptsize $\cH^0\cC(\mathbf 1) \rightleftarrows j_* R$}}
  \put(99,25){\makebox(0,0){\tiny splits onto uncountable $\prod_p R$}}
  \put(309,180){\makebox(0,0){\scriptsize\bfseries Definable Right-Leg Bar $\cC_{\mathrm f}(\mathbf 1)$}}
  \put(309,151){\makebox(0,0){\scriptsize $E \times_{Y^\natural} D^\natural \in \cQ$ (finite formulas)}}
  \put(309,136){\makebox(0,0){\tiny excludes infinite $D_J$; keeps probes \& levels}}
  \put(259,98){\makebox(0,0){\scriptsize\bfseries Proof A}}
  \put(259,84){\makebox(0,0){\tiny $B = \hocolim_{\cQ_{\mathrm b}} K(E)$}}
  \put(259,70){\makebox(0,0){\tiny \v{C}ech induction: $|H^0 B| \le \aleph_0$}}
  \put(359,98){\makebox(0,0){\scriptsize\bfseries Proof B}}
  \put(359,84){\makebox(0,0){\tiny well-order $\prec$ on $\Fb_p$ ($\cQ'$)}}
  \put(359,70){\makebox(0,0){\tiny $R\Gamma = \Hom_{\cQ'}[0] \to B_X[0]$}}
  \put(309,28){\makebox(0,0){\scriptsize Countable image in $\prod_p R \implies$ \textbf{no splitting}}}
\end{picture}
\caption{Left: in the ambient bar $\cC(\mathbf 1)$, the infinite prime coproduct $D_J$ splits $\cH^0\cC(\mathbf 1) \to j_* R$. Right: imposing definable right legs~\eqref{eq:definable-right-leg} excludes $D_J$ by quasi-compactness in $\cQ$, and both higher-bar proof paths bound the entire unfiltered degree-zero cohomology to a countable subset of $\prod_p R$.}
\label{fig:counterexample-repair}
\end{figure}

\subsection{Proof A: Countable homotopy colimit and \v{C}ech induction}
\label{subsec:proof-A}

Let $\cQ_{\mathrm b}$ be the category whose objects are $E \in \cQ$ such that $E_p$ is finite for every $p \nmid N$ (with no uniform bound on $|E_p|$ as $p$ varies), and whose morphisms $h : E' \to E$ have fibre cardinalities $|h_p^{-1}(x)|$ uniformly bounded independently of $p$ and $x$. Any morphism in $\cQ_{\mathrm b}$ is finite locally constant in $\sT$ (partition $E$ by fibre size and trivialize by definable enumerations without repetition), so $K(E) = R\Gamma(\sT/E, R)$ is covariantly functorial along $\cQ_{\mathrm b}$ via finite locally constant trace sums $h_\Sigma : K(E') \to K(E)$. Define
\begin{equation}
  B = \hocolim_{E \in \cQ_{\mathrm b}} K(E).
  \label{eq:hocolim-B}
\end{equation}
Evaluating at $p$ into $R^{E_p}$ and summing gives a compatible cocone $B \to R$ at every prime $p \nmid N$.

\begin{lemma}[Countability of $H^0 B$]
\label{lem:H0B-countable}
For every $E \in \cQ$ and every integer $a \ge 0$, the group $H^a(\sT/E, R)$ is countable. Consequently, $H^0 B$ is countable.
\end{lemma}

\begin{proof}
We induct on $a$. For $a = 0$, $H^0(\sT/E, R) = \Hom_{\cQ}(E, R)$ is countable because $\cQ$ is a countable site and $R$ is finite. For $a > 0$, every class in $H^a(\sT/E, R)$ vanishes upon restriction to some finite cover $\mathfrak U = \{U_j \to E\}$ in $\cQ$. By the first-quadrant \v{C}ech-to-derived spectral sequence~\cite[Tag~03AZ]{Stacks}, the kernel of $H^a(\sT/E, R) \to \prod_j H^a(\sT/U_j, R)$ has a finite filtration whose graded pieces are subquotients of $H^q(\sT/U_{j_0 \cdots j_r}, R)$ with $q < a$, each countable by the induction hypothesis. Since there are only countably many finite covers of $E$ in $\cQ$, $H^a(\sT/E, R)$ is a countable union of countable subgroups, hence countable.

Finally, the simplicial replacement computing~\eqref{eq:hocolim-B} is a countable direct sum of complexes $K(E)$ in each simplicial degree; each finite skeleton has countable cohomology by the skeletal cofibre sequences, and exactness of sequential filtered colimits implies countability of $H^0 B$.
\end{proof}

\begin{proof}[First proof of Theorem~\ref{thm:definable-bar}]
Work over an arithmetic open $U \subset S$, initially on a full subcategory of ordinary probes $T \to U$ that are separated algebraic spaces. Consider a terminal span $i_U T \xleftarrow{u} \mathcal D \xrightarrow{v} U$ in $\cA_U^{\mathrm f}$. By~\eqref{eq:definable-right-leg} and positive finiteness, $\mathcal D^\natural \in \cQ_{\mathrm b}$. For any probe coefficient $L$, put $M_{\mathcal D}(L) = \Map_{\mathcal D}^R(u^* L, R)$. For each $E \in \cQ$ and $d \in \mathcal D(A_E)$, forgetting supports on $T$ and pulling back via~\eqref{eq:tE} yields a natural map
\[
  M_{\mathcal D}(L) \otimes_R^{\mathbf L} c_U(T, L)
  \longrightarrow M_{\mathcal D}(L) \otimes_R^{\mathbf L} R\Gamma(\Spec A_E, (ud)^* L)
  \longrightarrow R\Gamma(\sT/E, t_E^* R) = K(E).
\]
Because $E \mapsto K(E)$ satisfies \v{C}ech descent on $\cQ$, the functor $\Map(-, K(-))$ to spaces is a sheaf on $\cQ$; hence the compatible family of maps on the presheaf $E \mapsto \mathcal D(A_E)$ factors uniquely (in mapping spaces) through its stackification $\mathcal D^\natural$, yielding by Yoneda a canonical pairing
\begin{equation}
  P_{\mathcal D} : M_{\mathcal D}(L) \otimes_R^{\mathbf L} c_U(T, L) \longrightarrow K(\mathcal D^\natural).
  \label{eq:terminal-pairing}
\end{equation}

Given a preceding ordinary probe span $T_0 \xleftarrow{l} H \xrightarrow{r} T$ with $\beta : l^* L_0 \to r^* L$, set $\mathcal D_0 = \mathcal D \times_{i_U T} i_U H$. Then $h : \mathcal D_0^\natural \to \mathcal D^\natural$ lies in $\cQ_{\mathrm b}$ (the finite right leg $r$ has uniformly bounded fibre cardinality via finite module generation on affine charts). Forgetting supports commutes with proper pullback along $l$ and finite summation along $r$ on separated spaces (proved without choosing compactifications via the nested diagonal restriction unit $\pi^* \pi_! L \simeq p_{2!} p_1^* L \to p_{2!} \Delta_* \Delta^* p_1^* L \simeq L$). Over $d \in \mathcal D(A_E)$, writing $E' = E \times_{\mathcal D^\natural} \mathcal D_0^\natural$, the base change $H_E = H \times_T \Spec A_E$ is \'etale-locally a finite disjoint union of finite universal homeomorphisms onto $\Spec A_E$, so topological invariance~\cite[Tag~04DY]{Stacks} identifies the finite direct image with the sum along $E' \to E$ under $t_E^*$. By the projection formula, this gives the balancing identity
\begin{equation}
  P_{\mathcal D}(\alpha, c_U(\beta) z) = h_\Sigma P_{\mathcal D_0}(\alpha \circ \beta, z).
  \label{eq:balancing-pairing}
\end{equation}

For an $n$-string $T_0 \leftarrow H_1 \to \cdots \to T_n$ followed by $i_U T_n \leftarrow \mathcal D \to U$, iterated pullback yields a chain $\mathcal D_0^\natural \to \mathcal D_1^\natural \to \cdots \to \mathcal D_n^\natural$ in $\cQ_{\mathrm b}$ and a map into the $n$-simplex of the simplicial replacement of~\eqref{eq:hocolim-B}. Face $0$ matches~\eqref{eq:balancing-pairing}, internal faces compose finite projections, and the last face composes with the terminal span; refinements form vertical grids whose subdivisions map compatibly to $B$. This yields a morphism of complexes
\begin{equation}
  \cA_U^{\mathrm f}(i_U(-), \mathbf 1) \otimes_{\cB_U^{\mathrm{sep}}}^{\mathbf L} c_U(-) \longrightarrow B,
  \label{eq:bar-to-B}
\end{equation}
whose evaluation at $p \in U$ agrees with the positive compact contraction~\eqref{eq:positive-contraction}.

Finally, any section $x \in \cH^0\cC_{\mathrm f}(\mathbf 1)(S)$ is represented on a nonempty Zariski open $U \subset S$ by a presheaf class (Lemma~\ref{lem:rigidity-etale-S}). Since the bar is the filtered colimit of bars over finite subcategories of probes, $x|_U$ uses only finitely many probes, all of which become separated algebraic spaces after shrinking $U$ once more by~\cite[Tag~0850]{Stacks}. Thus the residues of $x$ away from finitely many omitted primes lie in the image of the countable group $H^0 B$ (Lemma~\ref{lem:H0B-countable}). Countably many finite corrections leave the image of~\eqref{eq:Cf-restriction} countable.
\end{proof}

\subsection{Proof B: Split covers via well-orders and matrices on $\GL_2(\F_{p^d})$}
\label{subsec:proof-B}

A second argument avoids both the homotopy colimit~\eqref{eq:hocolim-B} and higher \v{C}ech cohomology counts, and extends directly to matrices on finite observations with unbounded positive ranks.

Expand $\mathcal L_N$ by a single binary relation symbol $\prec$, and interpret formulas simultaneously over all pairs $(p, \prec)$ where $p \nmid N$ and $\prec$ is a well-order of the countable field $K_p = \Fb_p$. Let $\cQ'$ be the resulting countable site (still with finite jointly surjective covers) and $\sT' = \Sh(\cQ')$.

\begin{lemma}[Exactness on $\cQ'$]
\label{lem:split-covers}
Every covering family $\{E_1, \dots, E_m \to E\}$ in $\cQ'$ admits a definable section $E \to \coprod_{i=1}^m E_i$. Consequently, global sections over every representable $E' \in \cQ'$ are exact on abelian sheaves, and for the constant sheaf $R$,
\begin{equation}
  R\Gamma(\sT'/E', R) \;\simeq\; \Hom_{\cQ'}(E', R)[0].
  \label{eq:exact-sections-Qprime}
\end{equation}
\end{lemma}

\begin{proof}
Write each $E_i$ as a definable quotient of a definable subset of $K^{r_i}$. For any target class $y \in E_p$, the subset of tuples representing elements of the fibre over $y$ is nonempty in at least one $E_i$. Choosing the least index $i$ with nonempty fibre and the lexicographically least tuple in $(K_p^{r_i}, \prec)$ gives a definable choice depending only on $y$, hence a section of the cover in $\cQ'$. Lifting a section of an epimorphism of sheaves on $E'$ locally and pulling back along the section proves exactness of $\Gamma(E', -)$, which passes to unbounded derived functors and gives~\eqref{eq:exact-sections-Qprime}.
\end{proof}

For any $X \in \cQ$, let $B_X$ be the $R$-module of functions on triples $(p, \prec, x)$ ($x \in X_p$) generated by finite fibre sums
\begin{equation}
  (p, \prec, x) \longmapsto \sum_{d \in D_{p,x}} w(p, \prec, d),
  \label{eq:BX-sum}
\end{equation}
where $D \to X$ is a morphism in the \emph{original} site $\cQ$ with finite fibres in every $K_p$ (no uniform bound required) and $w \in \Hom_{\cQ'}(D', R)$. Since $\cQ$ and $\cQ'$ are countable, $B_X$ is countable. Each $D \to X$ gives $\lambda_D : \Hom_{\cQ'}(D', R)[0] \to B_X[0]$ satisfying $\lambda_D h_\Sigma = \lambda_{D_0}$ strictly for every uniformly bounded finite map $h : D_0 \to D$ over $X$.

\begin{proof}[Second proof of Theorem~\ref{thm:definable-bar} (in families)]
Fix $U \in \cE$, $E \in \cQ$ with $\Spec A_E \to U$, and a target $Z$ over $U$ with constant coefficient $R$, finite positive projections, and $X = E \times_{U^\natural} Z^\natural \in \cQ$. On separated probes $T \to U$, let $T_E = E \times_{U^\natural} T^\natural \in \cQ$ and let $q_T : \sT'/T_E' \to T_{\et}$ be the induced topos morphism. Define the left $\cB_U^{\mathrm{sep}}$-module $G(T, L) = R\Gamma(\sT'/T_E', q_T^* L)$; forgetting supports and pulling back via $q_T^*$ gives a natural morphism $c_U \to G$ of left modules.

For the right module $M(T, L) = \cA_U^{\mathrm f}(i_U(T, L), (Z, R))$, each terminal apex $T \leftarrow \mathcal D \to Z$ yields $D_E \to X$ in $\cQ$ with finite positive fibres. By \v{C}ech descent (or split covers) on $\sT'/D_E'$, any cartesian coefficient arrow restricts functorially to $(u_E')^* q_T^* L \to R$ on $\sT'/D_E'$. Applying this restriction to $G(T, L)$ and composing with $\lambda_{D_E}$ via~\eqref{eq:exact-sections-Qprime} defines a natural morphism of right modules $M(-) \to \RHom_R(G(-), B_X[0])$. By derived tensor--Hom adjunction over $\cB_U^{\mathrm{sep}}$, we obtain
\begin{equation}
  M \otimes_{\cB_U^{\mathrm{sep}}}^{\mathbf L} c_U \longrightarrow M \otimes_{\cB_U^{\mathrm{sep}}}^{\mathbf L} G \longrightarrow B_X[0].
  \label{eq:tensor-hom-BX}
\end{equation}
Evaluating~\eqref{eq:tensor-hom-BX} at $(p, \prec, x)$ recovers the positive compact pairing at $x$ independently of the well-order $\prec$. For a section of $\cH^0\cC_{\mathrm f}(Z, R)(U)$ represented on a finite cover $\{U_i \to U\}$ in $\cE$, lift via finite-fibre \'etale-chart covers $E_i \to E$ in $\cQ$ (Lemma~\ref{lem:AE-properties}(2)), invert a single integer $m$ to separate the finitely many probes used on each $U_i$, and combine the local expressions~\eqref{eq:BX-sum} via a definable section of $\{E_i' \to E'\}$. Setting $U = S$, $Z = \mathbf 1$, and $E = \mathrm{pt}$ recovers countability of~\eqref{eq:Cf-restriction}.
\end{proof}

\begin{theorem}[Matrix-entry countability on $\GL_2(\F_{p^d})$]
\label{thm:matrix-countability}
Let $Y, Z$ be arithmetic projections over $S$ with constant coefficient $R$ such that $Y^\natural, Z^\natural \in \cQ$, the positive fibres of $Y$ are finite \'etale, the positive fibres of $Z$ are finite schemes, and sections of $Y$ over $A_E$ have representable separated finite-type rational graphs. Then as $\varphi$ ranges over \emph{all} morphisms of sheaves of $R$-modules
\begin{equation}
  \varphi : \cH^0\cC_{\mathrm f}(Y, R) \longrightarrow \cH^0\cC_{\mathrm f}(Z, R),
  \label{eq:sheaf-morph-YZ}
\end{equation}
the induced families of transition matrices $(a_p(z, y))_{z \in Z(K_p),\, y \in Y(K_p)}$ on the positive fibres form a countable set. In particular, for any fixed $d \ge 1$ and the finite \'etale equation $P^d b = b$ on $b \in \GL_2$, all sheaf endomorphisms of $\cH^0\cC_{\mathrm f}$ induce only countably many simultaneous matrices on $\GL_2(\F_{p^d})$.
\end{theorem}

\begin{proof}
Cover $Y^\natural$ by finitely many $E_i \in \cQ$ carrying lift points $y_i \in Y(A_{E_i})$ (for $P^d b = b$ on $\GL_2$, take $E = Y^\natural$ directly via the universal coordinate functions). Over $U_i = \Spec A_{E_i}$, the identity probe and terminal span $U_i \leftarrow U_i \xrightarrow{y_i} Y_{U_i}$ satisfy~\eqref{eq:definable-right-leg} (the graph pullback is an equalizer in $\cQ$) and define a section of $\cH^0\cC_{\mathrm f}(Y, R)(U_i)$ specializing at $e \in (E_i)_p$ to the delta vector $\delta_{y_i(e)}$. Applying $\varphi$ to this single section and invoking the family version of~\eqref{eq:tensor-hom-BX} on $U_i$ with $X_i = E_i \times Z^\natural$ describes all matrix entries $a_p(z, y_i(e))$ outside finitely many primes by a finite-sum formula~\eqref{eq:BX-sum} (allowing $\cQ'$-definable finite-fibre indexing sets when $E_i \to Y^\natural$ has infinite fibres, and original $\cQ$-indexing sets for $P^d b = b$). The finitely many omitted prime matrices are finite and Galois-equivariant, leaving only countably many simultaneous matrix families.
\end{proof}

\section{The Framed Arithmetic Action, Semilinear Cocycle, and Orbit Coalgebra}
\label{sec:framed}

\secguide{We construct the action of independent copies of $\Pi = \pi_1^{\et}(S)$ on framed families, prove the exact semilinear frame cocycle on general mixed rings, establish the orbit-coalgebra equivalence recovering the geometric turn on $M_{\bar b} \simeq V$, and prove faithfulness on nonzero positive cohomology.}

\subsection{Frame pseudo-torsors, the equivariant \'etale obstruction, and the semilinear cocycle}
\label{subsec:semilinear-cocycle}

Let $\Pi = \pi_1^{\et}(S)$ (with respect to a fixed reference fibre functor on $\FEt(S)$), and let $\cP = \varprojlim_j \widehat T_j$ be the inverse limit on $\cE$ of the pointed finite Galois covers of $S$. By Standing Input~\ref{ass:relative}(3), the right action of $\underline\Pi$ satisfies the \emph{pseudo-torsor} isomorphism $\cP \times \underline\Pi \xrightarrow{\sim} \cP \times \cP$ on $\cE$, and $\cP$ admits a global section after pulling back to the single simultaneous lift ring $\prod_{p \nmid N} W(\Fb_p)$ equipped with its Witt Frobenius lifts. Crucially, however, this Witt-ring test is faithfully flat over $S$ (an equivariant fpqc cover), \emph{not} an equivariant \'etale cover, and $\cP$ is \emph{not} a torsor on the equivariant \'etale site $\cE_{\et}$ over $S$.

\begin{remark}[Why $\cP$ is not a torsor on $\cE_{\et}$ over $S$]
\label{rem:pseudo-torsor-S}
By Lemma~\ref{lem:rigidity-etale-S}, every nonempty affine equivariant \'etale test $U \to S = \Spec \Z[1/23]$ in $\cE$ is a finite disjoint union of nonempty Zariski opens of $S$, so every generic component of $U$ has function field $\Q$. Consider the connected finite \'etale cover
\[
  T_0 = \Spec\bigl(\Z[1/23][x]/(x^2 - x + 6)\bigr) \longrightarrow S,
\]
which has discriminant $-23$ and generic field $\Q(\sqrt{-23})$. No nonempty equivariant \'etale test $U \to S$ admits an $S$-morphism to $T_0$, so $\widehat T_0(U) = \emptyset$. Thus neither the finite stage $\widehat T_0$ nor the inverse limit $\cP$ has local sections over $S$ in the equivariant \'etale topology. Moreover, if $J = \im(\widehat T_0 \to *)$ denotes the image of $\widehat T_0$ in the terminal sheaf on $\cE_{\et}$, then the module $\operatorname{coker}(R[J] \to R)$ is nonzero over $S$ (since $J(U) = \emptyset$ on every equivariant \'etale cover $U \to S$) yet pulls back to zero on $\widehat T_0$ and hence on $\cP$ (and on any pulled-back tower formed over $\cE_{\et}$). Consequently, modules on $\Sh(\cE_{\et})$ over $S$ \emph{cannot} be recovered by descent along $\cP$.

In contrast, $\cP$ (or its finite stages $P_j$) \emph{does} form a genuine locally nonempty torsor on the following sites, to which the orbit-coalgebra descent of Theorem~\ref{thm:orbit-coalgebra}(2) below is strictly restricted:
\begin{enumerate}
\item \emph{Pointed geometric positive charts} $\Spec \Fb_p$ (and condensed sets over $\Spec \Fb_p$), where every $T_j$ splits and $\cP_{\Fb_p}$ is a nonempty profinite right $\underline\Pi$-torsor;
\item \emph{Pure positive slices} $\cE_{\et}/U_p = (U_p)_{\et}$, where every finite stage $(T_j)_{U_p} \to U_p$ is a genuine finite \'etale $G_j$-torsor (and the inverse limit is a pro-\'etale $\underline\Pi$-torsor on $(U_p)_{\proet}$);
\item \emph{Ordinary scheme charts over $S$} in the ordinary \'etale or pro-\'etale topology (such as $Z = X_W$ in Section~\ref{sec:ordinary-proetale}, restricted to the open $W^\circ$ or $U = \coprod_{p \ne 23} X_p$ where $\Lambda$ acts freely), where every finite stage $(T_j)_Z \to Z$ is a genuine finite \'etale $G_j$-torsor in $Z_{\et}$ and $P = \varprojlim_j (T_j)_Z \to Z$ is a genuine pro-\'etale $\underline\Pi$-torsor in $Z_{\proet}$.
\end{enumerate}
\end{remark}

For a finite set of independent labels $I$, let $G = \Pi^I$ act on the right on $\cP^I$, and let $\Lambda \subset \Z^I$ denote the lattice of allowed independent window changes. On invertible lift tests carrying frames, the arithmetic family of Section~\ref{sec:comparison} carries the commuting shift action
\begin{equation}
  m : (b, y, n, k) \longmapsto (P^m b, \, P^m y, \, n - m, \, k + \partial m),
  \qquad (\partial m)_i = m_{i-1} - m_i,
  \label{eq:framed-shift}
\end{equation}
accompanied by the coherent coefficient equivalences $C_m$ of Proposition~\ref{prop:forward-exponents}. Every constant element $g \in \Pi^I$ (more generally, every lift-invariant section of $\underline\Pi^I$) acts by
\begin{equation}
  g : b \longmapsto b g^{-1}
  \label{eq:deck-action}
\end{equation}
leaving $(y, n, k)$ fixed on the framed chart. Because $P(b g^{-1}) = (P b)(P g^{-1}) = (P b) g^{-1}$ for lift-invariant $g$, the deck action~\eqref{eq:deck-action} commutes with~\eqref{eq:framed-shift}. On arbitrary mixed rings, however, general frame-change sections $g$ are \emph{not} lift-invariant, and the transport law acquires a mandatory twist.

\begin{proposition}[Semilinear cocycle on general mixed rings]
\label{prop:semilinear-cocycle}
Let $b_0, b_1, b_2$ be frames over an arbitrary invertible lift test $(A, s_A) \in \cE$, and define the sections $g_{01} = b_1^{-1} P^m b_0$ and $g_{12} = b_2^{-1} P^n b_1$ of $\underline\Pi^I(A)$. Then:
\begin{enumerate}
\item They satisfy the semilinear composition law
\begin{equation}
  b_2^{-1} P^{n+m} b_0 = g_{12} \, P^n(g_{01}).
  \label{eq:semilinear-cocycle}
\end{equation}
\item The untwisted product $g_{12} g_{01}$ equals $b_2^{-1} P^{n+m} b_0$ if and only if $P^n(g_{01}) = g_{01}$. In particular, the untwisted formula fails on the rational double cover $A = \Q \times \Q$ with $s_A(x, y) = (y, x)$: taking a constant frame $b_0$, $b_1 = b_0(1, h)$ ($h \ne 1$), and $m = n = 1$ gives $P(b_0 g_{01}^{-1}) = b_0(h, 1) \ne b_0(1, h)$.
\item Over any geometric positive point $\Spec \Fb_p$, every locally constant section of $\underline\Pi^I$ is fixed by $P$, so~\eqref{eq:semilinear-cocycle} reduces to the untwisted product $g_{12} g_{01}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $P$ is a ring-induced functor acting by $P(b h) = P(b) P(h)$, applying $P^n$ to $P^m b_0 = b_1 g_{01}$ gives $P^{n+m} b_0 = (P^n b_1) P^n(g_{01}) = b_2 g_{12} P^n(g_{01})$, proving~\eqref{eq:semilinear-cocycle} and~(2). For~(3), on $\Spec \Fb_p$ the scheme is connected, so $\underline\Pi^I(\Fb_p) = \Pi^I$ is constant and fixed by $\Fr_p$.
\end{proof}

\subsection{Exact orbit-coalgebra equivalence}
\label{subsec:orbit-coalgebra}

To replace external window operators $C_m$ on the output by a single linear group action while retaining exact recovery of every complex and map, we retain the coalgebra of frame orbits. Work in a Grothendieck topos $\sT$ in which we are given a group sheaf $\cG$, an argument sheaf $Y$, a \emph{genuine (i.e.\ locally nonempty)} right $\cG$-torsor $\cP \to Y$ (so $\cP \to Y$ is an epimorphism in $\sT$ and $\cP \times_Y \cP \simeq \cP \times \cG$), and a discrete group $\Lambda$ acting on $(Y, \cP)$ by commuting left translations $m : (y, b) \mapsto (my, F_{m,y} b)$ with $F_{m,y}(b g) = (F_{m,y} b) g$.

\begin{theorem}[Orbit-coalgebra equivalence and exact recovery]
\label{thm:orbit-coalgebra}
Let $\sT$ be any Grothendieck topos.
\begin{enumerate}
\item For \emph{any} sheaf of sets $D$ in $\sT$ (with no torsor assumption), let $H = R[D]$ be the free $R$-module sheaf with diagonal comultiplication $\Delta[d] = [d] \otimes [d]$ and counit $\varepsilon[d] = 1$. The slice extension-by-zero adjunction $r_! \dashv r^*$ along $r : \sT/D \to \sT$ induces an exact equivalence of abelian categories
\begin{equation}
  \Mod_R(\sT/D) \;\simeq\; \Comod_{R[D]}(\sT),
  \label{eq:slice-comod}
\end{equation}
with inverse sending a comodule $(M, \delta)$ to the equalizer $A = \Eq(r^* \delta, \eta_{r^* M}) \subset r^* M$.
\item Suppose in addition that $\cP \to Y$ is a \emph{locally nonempty} right $\cG$-torsor in $\sT$ equipped with a \emph{free} commuting left action of $\Lambda$. Put $D = \cP / \Lambda$ (sheaf quotient in $\sT$) with $\cG$-action $g \cdot [\bar b] = [\overline{b g^{-1}}]$ on $H = R[D]$. Then pulling back to $\cP$ and descending along $\cP \to D$ yields an exact equivalence between $\Lambda$-equivariant $R$-modules on $Y$ and $\cG$-equivariant $H$-comodules in $\sT$, extending to unbounded derived categories and preserving common-orbit tensor products. In particular, at a pointed geometric positive argument ($Y = \mathrm{pt}$, $\sT = \mathrm{Cond}$ over $\Spec \Fb_p$, where $\Lambda$ acts freely by the cyclotomic $23$-power root tower since $p^m \ne 1$ in $\Z_{23}^\times$ for $m \ne 0$) with chosen frame $b$ and $\phi(m) = b^{-1} F_m b$, the functor is
\begin{equation}
  M = R[\cP] \otimes_{R[\Lambda]}^{\mathbf L} V,
  \qquad [b] m = [F_{-m} b],
  \qquad \delta([b] \otimes v) = [\bar b] \otimes ([b] \otimes v),
  \label{eq:orbit-module}
\end{equation}
and the exact evaluation $M_{\bar b} = \{x : \delta(x) = [\bar b] \otimes x\}$ satisfies
\begin{equation}
  V \xrightarrow{\,\sim\,} M_{\bar b}, \quad v \longmapsto [b] \otimes v,
  \qquad
  \phi(m)([b] \otimes v) = [b] \otimes C_m v.
  \label{eq:exact-recovery}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $r_! : \Mod_R(\sT/D) \to \Mod_R(\sT)$ sends $A$ to the sheafification of $U \mapsto \bigoplus_{d \in D(U)} A(U, d)$~\cite[Tag~03DH]{Stacks}. It is exact and conservative (a section at $(U, d)$ vanishing in the sheafified direct sum vanishes locally at index $d$). Moreover, $r_! r^* N = R[D] \otimes_R N$ with comonad structure matching $(H, \Delta, \varepsilon)$. Applying the exact functor $r_!$ to $A = \Eq(r^* \delta, \eta_{r^* M})$ yields $\Eq(T\delta, \Delta_M) \subset TM$ (where $T = r_! r^*$). Coassociativity places $\delta(M)$ inside this equalizer, and $\varepsilon$ is its two-sided inverse on $\Eq(T\delta, \Delta_M)$ since $(\varepsilon \otimes \id)\delta = \id$. Thus the counit $r_! A \to M$ is an isomorphism; conversely, for $M = r_! A$, the unit $A \to \Eq(r^* \delta, \eta_{r^* r_! A})$ becomes an isomorphism after $r_!$, hence is an isomorphism by conservativity.

For~(2), because $\cP \to Y$ is a locally nonempty right $\cG$-torsor (an epimorphism in $\sT$ with $\cP \times_Y \cP \simeq \cP \times \cG$), effective descent along $\cP \to Y$ identifies $R$-modules on $\sT/Y$ with $\cG$-equivariant $R$-modules on $\sT/\cP$. Likewise, freeness of $\Lambda$ on $\cP$ gives $\cP \times_D \cP \simeq \Lambda \times \cP$ with $\cP \to D$ an epimorphism by definition of the sheaf quotient, so effective descent along $\cP \to D$ identifies $R$-modules on $\sT/D$ with $\Lambda$-equivariant $R$-modules on $\sT/\cP$. Because the $\cG$- and $\Lambda$-actions commute, descending the other way gives mutually inverse exact equivalences between $\Lambda$-equivariant modules on $Y$ and $\cG$-equivariant modules on $\sT/D$, which by~(1) are $\cG$-equivariant $H$-comodules. At a pointed geometric positive argument $Y = \mathrm{pt}$ with frame $b$, writing $g \in \cG$ gives the linear presentation~\eqref{eq:orbit-module} and
\[
  \phi(m)([b] \otimes v) = [b \phi(-m)] \otimes v = [F_{-m} b] \otimes v = [b] \otimes C_m v,
\]
proving~\eqref{eq:exact-recovery}. Exactness of the abelian equivalences passes directly to unbounded derived categories (and to coherent $\Lambda$-actions via free $\Lambda$-resolutions).
\end{proof}

By Remark~\ref{rem:pseudo-torsor-S}, Theorem~\ref{thm:orbit-coalgebra}(2) applies in particular (i) at every pointed geometric positive argument (giving~\eqref{eq:orbit-module}--\eqref{eq:exact-recovery}), and (ii) on ordinary pro-\'etale scheme charts $Z_{\proet}$ over $W^\circ$ or over $U = \coprod_{p \ne 23} X_p \subset X_W$ (Section~\ref{sec:ordinary-proetale}), where $P = \varprojlim_j (T_j)_Z \to Z$ is a genuine pro-\'etale $\underline\Pi^I$-torsor. It does \emph{not} apply to $\Sh(\cE_{\et})$ over $S$.

\begin{remark}[Unpointed ordinary \'etale charts via the idempotent site]
\label{rem:unpointed-descent}
Suppose $\sT$ is a Grothendieck topos in which \emph{every finite stage} $P_j \to Y$ is already a locally trivial finite $G_j$-torsor (such as $\sT = Z_{\et}$ for an ordinary $S$-scheme $Z$, or $\sT = (U_p)_{\et}$ on any pure positive slice---explicitly \emph{not} $\Sh(\cE_{\et})$ over $S$, where Remark~\ref{rem:pseudo-torsor-S} rules out local triviality already at $T_0$). Even when the inverse limit $\varprojlim_j P_j$ lacks local sections in $\sT$, the sheaf of locally constant finite-stage functions $B = \colim_j R^{P_j}$ is faithfully flat over $R$ (locally a filtered colimit of split-injective finite free algebras $R^{G_j}$). Passing to the auxiliary site $\sT'$ of pairs $(U, e)$ with $e \in B(U)$ an idempotent, covered by pulls from $\sT$ and finite orthogonal idempotent partitions, gives $\Mod_R(\sT') \simeq \Mod_B(\sT)$ via $N \mapsto ((U,e) \mapsto e N(U))$. Because each $P_j$ is locally trivial in $\sT$, the sheet indicators on trivializing covers glue in $\sT'$ to a global tautological section of $a^* P_j$ compatibly in $j$, so $\cP = \lim_j a^* P_j$ is a genuine (globally trivialized) right $\cG$-torsor in $\sT'$. Applying Theorem~\ref{thm:orbit-coalgebra}(2) on $\sT'$ recovers $a^* V$ as a $B$-module with compatible smooth $G_j$-descent, and taking invariants via the exact equivalence $R^{P_j} \otimes_R M^{G_j} \xrightarrow{\sim} M$ (proved using the orthogonal sheet indicators without inverting $|G_j|$) recovers $V$ on $\sT$.
\end{remark}

\begin{proposition}[Faithfulness on nonzero positive cohomology]
\label{prop:faithfulness}
At any pointed positive stationary argument over $S = \Spec \Z[1/23]$ with $V \ne 0$, the linear action of $G = \Pi^I$ on $M$ in~\eqref{eq:orbit-module} is faithful.
\end{proposition}

\begin{proof}
It suffices to treat one axis ($|I| = 1$). An element $x \in \Pi$ fixing every orbit in $D = \cP / \Lambda$ lies in $\bigcap_{g \in \Pi} g \phi(\Lambda) g^{-1} \subset \phi(\Lambda)$. All conjugates of $x$ have the same cyclotomic value in $\Z_{23}^\times$, which separates the integral powers $p^m$ ($m \in \Z$), so $x$ is fixed by conjugation and hence central in $\Pi$. We claim that no nontrivial power $\phi(m)$ ($m \ne 0$) is central in $\Pi$. Indeed, for each $r \ge 1$, the splitting field of $X^{23^r} - 23$ over $\Q(\zeta_{23^r})$ is unramified outside $23$ and has Galois group cyclic of order $23^r$ (a proper subgroup would place a $23$rd root of $23$ inside an abelian extension of $\Q$, impossible since $X^{23} - 23$ is Eisenstein at $23$ and its real root field is non-normal over $\Q$). Conjugation by $\Pi$ acts on this Galois group by the $23$-adic cyclotomic character; if $\phi(m)$ were central, then $p^m \equiv 1 \pmod{23^r}$ for all $r \ge 1$, forcing $m = 0$. Hence every nonidentity element of $\Pi$ moves a nonzero orbit summand of $M$.
\end{proof}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,192)(0,0)
  \put(0,0){\includegraphics{figures/fig3_framed_vs_fixed.pdf}}
  \put(112,174){\makebox(0,0){\scriptsize\bfseries Framed Orbit Coalgebra (Positive)}}
  \put(50,127){\makebox(0,0){\tiny $F_{-1}b$}}
  \put(102,146){\makebox(0,0){\tiny $b$}}
  \put(174,127){\makebox(0,0){\tiny $F_1 b$}}
  \put(143,157){\makebox(0,0){\tiny $F_1$}}
  \put(128,120){\makebox(0,0){\tiny $g \in \Pi^I$}}
  \put(92,92){\makebox(0,0){\tiny $bg^{-1}$}}
  \put(144,85){\makebox(0,0){\tiny $\cP \to D = \cP/\Lambda$}}
  \put(112,60){\makebox(0,0){\scriptsize $M = R[\cP] \otimes_{R[\Lambda]}^{\mathbf L} V$,\; $H = R[D]$}}
  \put(112,32){\makebox(0,0){\scriptsize $M_{\bar b} \simeq V$,\; $(b^{-1}F_m b) = C_m$}}
  \put(323,174){\makebox(0,0){\scriptsize\bfseries Bare Fixed Fibre (Obstructed)}}
  \put(323,156){\makebox(0,0){\tiny $z^3+z^2-2z-1=0$}}
  \put(282,130){\makebox(0,0){\tiny $h$}}
  \put(364,130){\makebox(0,0){\tiny $h$}}
  \put(323,101){\makebox(0,0){\tiny $h(z)=z^2-2 \equiv \Fr_2$}}
  \put(323,64){\makebox(0,0){\scriptsize $\operatorname{Cent}(P) = R[P] \implies \Pi \twoheadrightarrow C_3$}}
  \put(323,26){\makebox(0,0){\scriptsize\bfseries Blocked: Minkowski \& $3 \nmid 22$}}
\end{picture}
\caption{Left: in the framed family, $g \in \Pi^I$ moves orbit rails $b \mapsto b g^{-1}$ in $\cP$, while the stabilizer element $b^{-1} F_m b$ acts on the recovered orbit summand $M_{\bar b} \simeq V$ by the exact geometric turn $C_m$. Right: forcing $\Pi$ to act continuously on the bare fixed fibre $R^3$ of $z^3 + z^2 - 2z - 1 = 0$ at $p = 2$ commuting with $h(z) = z^2 - 2$ forces an impossible cyclic cubic quotient of $\Pi = \pi_1^{\et}(\Spec \Z[1/23])$.}
\label{fig:framed-vs-fixed}
\end{figure}

\section{Obstructions: Constant Unit, Bare Fixed Fibres, and Infinitely Many Degrees}
\label{sec:obstructions}

\secguide{We prove three sharp unconditional boundary theorems: the impossibility of a constant arithmetic unit with full rational frame maps, the impossibility of a continuous $\Pi$-action on every bare fixed compact fibre over any finite localization $\Z[1/N]$, and an independent calculation in infinitely many negative cohomological degrees on $B\mu_{23}$.}

\subsection{Obstruction to a constant arithmetic unit}

\begin{proposition}[Constant-unit obstruction via full rational frames]
\label{prop:constant-unit-obstruction}
Over $S = \Spec \Z[1/23]$ with $R = \Z/23^\nu$ (or $\Z/5^\nu$), the pullback-and-trace endomorphism on the framed point of $\PP^1$ induced by refining with a second full rational frame acts on the matched unit at prime $p$ by multiplication by $|\GL_2(\F_p)| = (p^2 - 1)(p^2 - p)$. In particular,
\[
  |\GL_2(\F_7)| = 2016 \equiv 15 \pmod{23} \quad (\equiv 1 \pmod 5),
\]
\[
  |\GL_2(\F_{11})| = 13200 \equiv 21 \pmod{23} \quad (\equiv 0 \pmod 5).
\]
Consequently, no realization whose arithmetic unit is the ordinary constant \'etale sheaf $R$ on $S$ can carry both the pullback and trace of full rational level maps.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:level-lattice}(1) applied to $D = \{0\}$ and $d = 1$, adding a full rational frame is a finite \'etale cover of rank $|\GL_2(\F_p)|$ at $p$. Pullback followed by trace on the constant sheaf $R$ multiplies by the degree $|\GL_2(\F_p)|$. Because an endomorphism of the constant sheaf $R$ on the connected scheme $S$ is multiplication by a single element of $R$, it cannot specialize simultaneously to $15$ at $p = 7$ and $21$ at $p = 11$ modulo $23$ (nor to $1$ and $0$ modulo $5$). In our direct realization $\cC_{\mathrm f}(\mathbf 1)$, this endomorphism is realized instead by the level span~\eqref{eq:level-equation} itself.
\end{proof}

\subsection{Impossibility of a continuous action on every bare fixed fibre}
\label{subsec:fixed-fibre-obstruction}

Figure~\ref{fig:framed-vs-fixed} contrasts the framed orbit-coalgebra action of Section~\ref{sec:framed} with the stronger requirement that the entire arithmetic group $\Pi$ act continuously on each \emph{bare fixed compact fibre} $V_p$, realizing the geometric Frobenius turn and commuting with base-defined geometric endomorphisms of the unclosed support. We now prove that this stronger requirement is impossible.

\begin{theorem}[Bare fixed-fibre obstruction]
\label{thm:fixed-fibre-obstruction}
\leavevmode
\begin{enumerate}
\item Over $S = \Spec \Z[1/23]$ and any nonzero finite ring $R = \Z/\ell^\nu\Z$, there is a bounded rank-two modification input with finite free closed support
\begin{equation}
  T = \Spec R_0[z]/(z^3 + z^2 - 2z - 1)
  \label{eq:cubic-support}
\end{equation}
and a base-defined order-$3$ automorphism $h(z) = z^2 - 2$ whose full compact-support value at $p = 2$ is $R^3$ in degree $0$, with geometric turn and $h$ both acting by a $3$-cycle $P$. No continuous homomorphism $\rho : \Pi \to \Aut_R(R^3)$ can simultaneously commute with $P$ and contain $P$ in its image.
\item More generally, for \emph{any} finite localization $S = \Spec \Z[1/N]$, \emph{any} retained prime $p \nmid N$, and \emph{any} nonzero finite ring $R$, there exists a finite free horizontal support of prime rank $r > \max(N, p, 2)$ with a base-defined order-$r$ automorphism acting as an $r$-cycle equal to the geometric turn at $p$, ruling out a continuous $\pi_1^{\et}(S)$-action on the bare fixed fibre $R^r$ commuting with base-defined endomorphisms.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), consider the trivial rank-two bundle on $\PP^1_S$ with full standard frame at $\infty$ (fixing the global trivialization), and insert one elementary modification and its reverse at an affine slot while keeping the intermediate projective direction restricted to the closed subscheme $T$ of~\eqref{eq:cubic-support} (which has discriminant $49$ and is finite free of rank $3$ over $R_0 = \Z[1/23]$). Direct reduction modulo $z^3 + z^2 - 2z - 1$ (or evaluation at $z = \zeta_7 + \zeta_7^{-1}$) gives
\[
  h(z) = z^2 - 2, \qquad h^2(z) = -z^2 - z + 1, \qquad h^3(z) = z,
\]
so $h$ is an automorphism of $T$ over $S$ of order $3$. Modulo $2$, $z^3 + z^2 - 2z - 1 \equiv z^3 + z^2 + 1$ is irreducible separable over $\F_2$ (no roots in $\F_2$), and $h(z) \equiv z^2 \pmod 2$ coincides with $\Fr_2$. Hence at $p = 2$, the compact fibre is $R^3$ in degree $0$, and both $h$ and the geometric turn act by the same $3$-cycle matrix $P$.

Suppose $\rho : \Pi \to \Aut_R(R^3)$ is continuous, commutes with $P$, and has $P \in \im(\rho)$. On the cyclic basis $\{e, P e, P^2 e\}$ of $R^3$, any $R$-linear endomorphism commuting with $P$ is uniquely determined by the image of $e$, so the centralizer of $P$ in $\End_R(R^3)$ is the commutative subalgebra $R[P]$. Hence $\im(\rho)$ is a finite \emph{abelian} group of order divisible by $3$, which therefore surjects onto $C_3$. Thus $\Q$ would admit a cyclic cubic Galois extension $K/\Q$ unramified outside $23$. However:
\begin{itemize}
\item if $K/\Q$ is unramified at $23$, it is unramified at all finite primes, contradicting Minkowski's discriminant bound $|D_K|^{1/2} \ge \frac{3^3}{3!}(\frac{\pi}{4})^{r_2} > 1$;
\item if $K/\Q$ is ramified at $23$, then inertia at $23$ has order $3$, which is tame ($3 \ne 23$) and therefore injects into $\F_{23}^\times \cong \Z/22\Z$ (via $g \mapsto g(\pi)/\pi \bmod \mathfrak m$, whose kernel is a pro-$23$ group), impossible since $3 \nmid 22$.
\end{itemize}
This contradiction proves~(1).

For~(2), choose a prime $r > \max(N, p, 2)$. The same tame-inertia and Minkowski argument shows that $\pi_1^{\et}(\Spec \Z[1/N])$ has no continuous quotient $C_r$, since $r > s - 1$ for every prime $s \mid N$. Consider the Galois extension $\Q(\zeta_r, p^{1/r})/\Q$; it has degree $r$ over $\Q(\zeta_r)$ because $p \ne r$ is unramified in $\Q(\zeta_r)$ and has valuation $1$ there. Pick a nonidentity element $\sigma \in \Gal(\Q(\zeta_r, p^{1/r})/\Q(\zeta_r))$. By Chebotarev density, there is a prime $s \nmid Npr$ whose Frobenius is conjugate to $\sigma$; thus $s \equiv 1 \pmod r$ and $p$ is not an $r$th power modulo $s$, so $p$ generates the unique order-$r$ quotient of $(\Z/s\Z)^\times$. Taking the unique degree-$r$ subfield $L \subset \Q(\zeta_s)$, $p$ is unramified in $L$ with Frobenius of order $r$. Realizing $\OO_L[1/N]$ as a closed horizontal support inside a product of projective modification directions with its cyclic Galois generator $h$ gives compact value $R^r$ at $p$ with $r$-cycle $P$, reproducing the same abelian-centralizer contradiction.
\end{proof}

\begin{remark}[The maximal smooth shadow and the $S_3$ cover of discriminant $-23$]
\label{rem:smooth-shadow}
At a stationary module $V$ with frame torsor $P$, shift lattice $\Lambda$, and $\phi : \Lambda \to G$, the largest $G$-smooth submodule visible inside the framed algebra is
\[
  \cL(V) = \bigl\{f \in \LC(P, V) : f(F_m z) = C_m f(z) \text{ for all } m, z\bigr\},
\]
whose evaluation image at $b$ is $\bigcup_{K \triangleleft_{\mathrm o} G} V^{\phi^{-1}(K)}$ (via $\Hom_G(W, \cL(V)) \simeq \Hom_\Lambda(W|_\phi, V)$). In Theorem~\ref{thm:fixed-fibre-obstruction}(1), even though no bare $3$-dimensional $\Pi$-action exists on $R^3$, the \emph{unramified} cubic $x^3 - x - 1$ (discriminant $-23$, Galois group $S_3$) has Frobenius at $2$ acting as a $3$-cycle on its $6$ sheets (two orbits of size $3$), yielding a $6$-dimensional smooth $\Pi$-representation in $\cL(R^3)$ surjecting equivariantly onto $R^3$---precisely because the nonabelian group $S_3$ moves between the two orbits rather than stabilizing a single $3$-dimensional fibre!
\end{remark}

\subsection{An independent calculation in infinitely many degrees on $B\mu_{23}$}
\label{subsec:bmu23}

The next theorem provides a completely explicit, bar-independent benchmark confirming that the compact-support complex of a matched rank-two stack can be nonzero in infinitely many negative degrees even when its degree-$0$ norm vanishes.

\begin{theorem}[Infinitely many negative degrees on $B\mu_{23}$]
\label{thm:bmu23}
Let $S = \Spec \Z[1/23]$, $R = \Z/23^\nu\Z$ ($\nu \ge 1$), and consider on $\PP^1_S$ the trivial rank-two bundle stratum with one identity modification away from the level, closing height $d = 22$, and level structure given by a basis modulo the scalar subgroup $\mu_{23}$ satisfying $a^{23} = 1$, $P^{22} a = a$. Then for every prime $p \ne 23$:
\begin{enumerate}
\item Over $\Fb_p$, the matched stack is the classifying stack $BH$ with $H = \mu_{23}(\Fb_p) \cong \Z/23\Z$, and one forward Frobenius turn acts on $H$ by $t \mapsto t^p$.
\item Its compactly supported cohomology groups are
\begin{equation}
  H_c^0(BH, R) = R, \qquad
  H_c^{-(2i-1)}(BH, R) = R/23R, \qquad
  H_c^{-2i}(BH, R) = R[23] \qquad (i \ge 1),
  \label{eq:bmu23-cohom}
\end{equation}
where $R[23] = \ker(23 : R \to R)$, and on both $H_c^{-(2i-1)}$ and $H_c^{-2i}$ ($i \ge 1$) the forward Frobenius turn acts by multiplication by $p^i \bmod 23$.
\item For derived complete $\Z_{23}$, the even negative groups vanish while $H_c^{-(2i-1)} \cong \F_{23}$ for all $i \ge 1$. For $\nu = 1$ ($R = \F_{23}$), the degree-$0$ norm map from the full-basis point to $BH$ is multiplication by $23 = 0$, whereas $H_c^{-k}(BH, \F_{23}) \cong \F_{23}$ is nonzero in every degree $k \ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), by Fermat's Little Theorem $23 \mid (p^{22} - 1)$ for every prime $p \ne 23$, so every $23$rd root of unity in $\Fb_p$ satisfies $P^{22} a = a$. A full compatible basis trivializes both the rank-two bundle and the closing isomorphism uniquely, reducing the fully based stack to a point; quotienting by the scalar $\mu_{23}$-action yields $BH$ with $H = \mu_{23}$, on which one forward turn sends $t \mapsto t^p$.

For~(2), the \v{C}ech nerve of the point atlas $\Spec \Fb_p \to BH$ has $n$-simplices $H^n$. By~\cite[Theorem~6.2.13]{LZ12}, compact pushforward $R\pi_! R$ is computed by finite sums along the face maps, i.e.\ the group homology chain complex $C_\bullet(H, R)$ placed in cohomological degrees $-n \le 0$. Choosing a generator $t$ of $H$ and writing $N = \sum_{j=0}^{22} t^j$, the standard periodic free $\Z[H]$-resolution of $\Z$~\cite{Bro82},
\[
  \cdots \xrightarrow{\,N\,} \Z[H] \xrightarrow{\,t-1\,} \Z[H] \xrightarrow{\,N\,} \Z[H] \xrightarrow{\,t-1\,} \Z[H] \longrightarrow \Z \longrightarrow 0,
\]
becomes upon applying $-\otimes_{\Z[H]} R$ (trivial $H$-action) the cohomological complex
\[
  \cdots \xrightarrow{\,23\,} R^{(-3)} \xrightarrow{\,0\,} R^{(-2)} \xrightarrow{\,23\,} R^{(-1)} \xrightarrow{\,0\,} R^{(0)} \longrightarrow 0,
\]
whose cohomology is immediately~\eqref{eq:bmu23-cohom}.

To compute the Frobenius turn, choose $1 \le a \le 22$ with $a \equiv p \pmod{23}$ and set $S_a = 1 + t + \cdots + t^{a-1}$, so $(t - 1) S_a = t^a - 1$ and $S_a N = a N$. Lift $t \mapsto t^a$ semilinearly to the periodic resolution by sending the free generator $e_{2j}$ in homological degree $2j$ to $a^j e_{2j}$ and $e_{2j+1}$ to $a^j S_a e_{2j+1}$. Checking the two differentials:
\begin{align*}
  d(f_{2j+1}(e_{2j+1})) &= a^j S_a (t - 1) e_{2j} = a^j (t^a - 1) e_{2j} = f_{2j}((t - 1) e_{2j}), \\
  d(f_{2j}(e_{2j})) &= a^j N e_{2j-1} = a^{j-1} (a N) e_{2j-1} = N \cdot a^{j-1} S_a e_{2j-1} = f_{2j-1}(N e_{2j-1}),
\end{align*}
where the last equality uses $\gcd(a, 23) = 1$ so $\sum_{k=0}^{22} t^{ak} = N$. Since $f_0 = \id$ preserves augmentation, comparison of free resolutions identifies $f_\bullet$ with the turn on the \v{C}ech nerve. After coinvariants ($t \mapsto 1$, $S_a \mapsto a$), both degree $-(2i-1)$ and degree $-2i$ are multiplied by $a^i \equiv p^i \pmod{23}$. Assertion~(3) follows directly from the transition maps $R_{\nu+1}[23] \to R_\nu[23]$ being zero and from the norm of $H$ being $|H| = 23$.
\end{proof}

\section{Ordinary \'Etale Realization versus Pro-\'Etale Completion and Base Change}
\label{sec:ordinary-proetale}

\secguide{We construct the ordinary \'etale realization $\cE_X(K)$ on the arithmetic power scheme $X_W$, prove the sharp Artin--Schreier base-change obstruction on every quasi-compact small \'etale base, prove exactness and arbitrary base change for pro-\'etale $j_*$ on disjoint clopens, and delineate the exact trade-offs of the pro-\'etale completion $\sfV_X(K) = j_* j^* \nu_Z^* \cE_X(K)$.}

\subsection{The Cartier divisor $M$, power scheme $W$, and ordinary realization $\cE_X(K)$}
\label{subsec:ordinary-realization}

To pass from the lift site $\cE$ to ordinary \'etale complexes on schemes (retaining nonzero horizontal germs at characteristic zero), introduce the integral parameter domain
\begin{equation}
  B = \bigl\{f \in \Q[T] : f(p) \in \Z_{(p)} \text{ for all } p \nmid N\bigr\},
  \qquad M = \Spec B/(T).
  \label{eq:cartier-base}
\end{equation}
For each $p \nmid N$, evaluation at $T = p$ gives $B/p^m B \cong \Z/p^m\Z$ (dividing by $p^m$ preserves all other valuation conditions), so $B$ is faithfully flat over $R_0$. In $B/(T)$, the elements $T/p$ yield orthogonal idempotents isolating each prime point $\Spec \F_p \hookrightarrow M$ as a clopen subscheme, leaving a single rational point $\Spec \Q$ as the complement of the open union $U_M = \coprod_{p \nmid N} \Spec \F_p$.

Over $M$, for every pointed finite Galois cover $T_0 \to U = S \setminus P$ with group $G$, form the finite \'etale scheme over $M$ equal to a single point over $P$ and to $\underline{\Aut}_G(T_0)$ pulled back to $M_U$, with refinement transitions sending each newly removed prime $p$ to the Frobenius automorphism on the sheets of $(T_0)_p$. Let $w : W \to M$ be the inverse limit of these finite \'etale schemes. Then $W$ is absolutely flat (every principal ideal is generated by an idempotent), each prime fibre $W_p$ is $\Spec \F_p$ (open and closed in $W$), and the geometric rational fibre of $W \to M$ is the profinite space $\Gamma = \Gal(\Qb/\Q)$ with Galois acting by conjugation.

For an ordinary scheme argument $X \to S$, set $X_M = X \times_S M$, $X_W = X \times_S W$, let $b_p : X_p \hookrightarrow X_W$ be the clopen prime inclusion, and define the sheaf-valued bar on $X_M$ by
\begin{equation}
  \Psi_X(K) = \int^{D \in \cB_{X_M}} \underline{\Map^R(d_{X_M} D, \widehat a^* K)} \otimes_R^{\mathbf L} R\pi_{D!} L_D,
  \label{eq:Psi-XM}
\end{equation}
where $a : X_M \to X$ and $d_{X_M} D$ is the lifted probe. The finite function algebras of the defining stages of $W$ act on $\Psi_X(K)$ via the tautological variable $c = b^{-1} P b$, giving an action of $\cJ = (w_X)_* R$.

\begin{theorem}[Ordinary \'etale realization on $X_W$ and horizontal detection]
\label{thm:ordinary-realization}
Let $R = \Z/23^\nu\Z$ (or $R = \Z/m\Z$ on relative Deligne--Mumford projections over $M$) and write $S_p(k_p^* K)$ for the positive compact realization of Theorem~\ref{thm:direct-comparison} at prime $p$. Set
\begin{equation}
  \cE_X(K) = w_X^* \Psi_X(K) \otimes_{w_X^* \cJ}^{\mathbf L} R \;\in\; D_{\et}(X_W, R).
  \label{eq:EX}
\end{equation}
Then:
\begin{enumerate}
\item For every retained prime $p$, the ordinary \'etale inverse image recovers the entire compact complex:
\begin{equation}
  b_p^* \cE_X(K) \;\simeq\; S_p(k_p^* K).
  \label{eq:EX-prime}
\end{equation}
\item For $f_X : X_W \to X$ and $\cR_X = f_{X*} R_{X_W}$, the right adjoint $Rf_{X*} : D_{\et}(X_W, R) \to D_{\et}(X, \cR_X)$ is fully faithful and satisfies $Ri_p^! Rf_{X*} F \simeq b_p^* F$.
\item If $X \to S$ is of \emph{finite presentation} and $L$ is an ordinary \'etale complex on $X$ with constructible cohomology sheaves $\cH^i L$, then the canonical map $L|_{X_W} \to \cE_X(I_X L)$ is injective in every cohomological degree at every characteristic-zero geometric point of $X_W$. (Finite presentation is essential: the assertion fails for $X = \Spec \Q$.)
\end{enumerate}
\end{theorem}

\begin{proof}
Because $v_p : X_p \hookrightarrow X_M$ is clopen, restriction of ordinary probes from $X_M$ to $X_p$ admits a left adjoint (extension by clopen composition: on any span out of $X_p$, the left leg forces the apex over $X_p$ and the right leg stays \'etale by openness). Contracting the coend~\eqref{eq:Psi-XM} via this adjunction gives $v_p^* \Psi_X(K) \simeq S_p(k_p^* K)$. Passing from $\cJ$-modules on $X_M$ to \'etale $R$-modules on $X_W$ is an equivalence (over a strict henselization of $X_M$, $W$ is a profinite inverse limit of finite disjoint copies, so germs on the profinite fibre come from clopen neighbourhoods and clopen idempotent evaluations are jointly conservative), yielding~\eqref{eq:EX-prime}.

For~(2), at a prime $p$, evaluation of $\cR_X$ projects to the isolated clopen summand where the counit is the identity by closed base change; at a characteristic-zero geometric point, ordinary pointed \'etale neighbourhoods pulled back to $X_M$ are cofinal (finite equations on $X_M$ descend after inverting finitely many primes), giving stalk $C(\Gamma, R)$ and exact counit equivalence on all stalks.

For~(3), suppose a nonzero germ of $\cH^i L|_{X_W}$ at a characteristic-zero point were killed in $\cE_X(I_X L)$. Represent it on a finite-presentation affine \'etale neighbourhood where its image vanishes; its nonzero locus is constructible. Because $X \to S$ is of finite presentation, finitely many defining equations and inequations descend after inverting finitely many primes to a finite-stage automorphism scheme of $W$. By Chevalley's theorem~\cite[Tag~054K]{Stacks}, its image contains an open in the relevant component, which by Chebotarev density meets infinitely many Frobenius sections at positive fibres---contradicting the isomorphism~\eqref{eq:EX-prime} at every prime $p$.
\end{proof}

\subsection{The Artin--Schreier obstruction to small \'etale base change}
\label{subsec:AS-obstruction}

Although~\eqref{eq:EX-prime} holds on every clopen prime fibre, the ordinary small \'etale pullback $\tilde f^* \cE_X(K)$ along a general morphism $f : X' \to X$ (such as specialization to a collision) need \emph{not} agree with $\cE_{X'}(\widehat f^* K)$. This failure is unavoidable on any quasi-compact ordinary scheme base.

\begin{theorem}[Small \'etale Artin--Schreier obstruction]
\label{thm:AS-obstruction}
Consider the rank-two moving scalar-frame family on the trivial plane with opposite central changes at $x$ and $0$, whose closing at prime $p$ is the Artin--Schreier cover
\begin{equation}
  \pi_p : \A^1_t \longrightarrow \A^1_x, \qquad t^p - t = x, \qquad L_p = (\pi_p)_! R,
  \label{eq:AS-cover}
\end{equation}
with standard basis $\{e_c : c \in \F_p\}$ and marked vector $e_0$ over $x = 0$. Let $B$ be \emph{any} quasi-compact scheme over $S$ meeting infinitely many retained primes, let $s_0 : B \to \A^1_B$ be the zero section, and let $F$ be an ordinary small \'etale $R$-sheaf on $\A^1_B$ whose restriction to the geometric fibre over each such prime $p$ is $L_p$. Then:
\begin{enumerate}
\item For every global section $m \in \Gamma(B, s_0^* F)$, there exists an integer $d \ge 1$ such that at every geometric point over a retained prime $p > d$, the value of $m$ in $R[\F_p]$ is invariant under translation by $\F_p$. In particular, no section of $s_0^* F$ specializes to $e_0$ at infinitely many primes.
\item For $B = W$ and $F = j_{\et *}(L_p)_p$, the image of $\Gamma(W, s_0^* F) \to \prod_{p \nmid N} R[\F_p]$ is precisely
\begin{equation}
  \Bigl\{(v_p)_p : v_p \in R \sum_{c \in \F_p} e_c \text{ for almost all } p\Bigr\}.
  \label{eq:AS-exact-image}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Represent $m \in \Gamma(B, s_0^* F)$ locally along $s_0(B)$ by standard \'etale neighbourhoods $U_\alpha \to \A^1_B$~\cite[Tag~0G1A]{Stacks} carrying sections $m_\alpha \in F(U_\alpha)$ agreeing with $m$ on the preimage of $s_0(B)$. Shrinking to the open locus of agreement along $s_0(B)$ and using quasi-compactness of $B$ yields finitely many standard \'etale neighbourhoods covering $s_0(B)$. Each standard \'etale algebra is a localization of a single monic polynomial equation; let $d$ be the maximum of these finitely many monic degrees.

For any retained prime $p > d$ and any geometric point over $p$, choose one of these neighbourhoods $U_\alpha$ through a lift of $0$. Its connected component on the geometric fibre over $\Fb_p$ is a smooth integral curve generically of degree at most $d$ over $\A^1_x$. Because the Artin--Schreier extension~\eqref{eq:AS-cover} is Galois of prime degree $p$ over $\Fb_p(x)$ and $p > d$, it remains irreducible of degree $p$ over the function field of that component. Hence any section of $L_p$ on that component is $\F_p$-translation-invariant at its generic point, and therefore everywhere on the connected component (since $L_p$ is finite locally constant). Evaluating at the chosen lift of $0$ proves~(1). For~(2), every tuple of invariant vectors already extends across $\A^1_W$ by direct image, and finitely many exceptional vectors at individual primes can be inserted on the isolated clopens $W_p$ by extension by zero.
\end{proof}

Because the marked point $t = 0$ in $P t = t$ is an admissible right transfer in $\cC_{\mathrm f}$ yielding a class over $x = 0$ specializing to $e_0$ at \emph{every} $p$, Theorem~\ref{thm:AS-obstruction} proves that small \'etale pullback $s_0^* \cE_{\A^1}(K)$ cannot agree with $\cE_S(s_0^* K)$.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,198)(0,0)
  \put(0,0){\includegraphics{figures/fig4_degrees_and_basechange.pdf}}
  \put(103,180){\makebox(0,0){\scriptsize\bfseries Infinitely Many Degrees ($B\mu_{23}$)}}
  \put(34,120){\makebox(0,0){\scriptsize $R$}}
  \put(78,120){\makebox(0,0){\scriptsize $R$}}
  \put(122,120){\makebox(0,0){\scriptsize $R$}}
  \put(168,120){\makebox(0,0){\scriptsize $R$}}
  \put(34,102){\makebox(0,0){\tiny $-3$}}
  \put(78,102){\makebox(0,0){\tiny $-2$}}
  \put(122,102){\makebox(0,0){\tiny $-1$}}
  \put(168,102){\makebox(0,0){\tiny $0$}}
  \put(56,127){\makebox(0,0){\tiny $0$}}
  \put(100,127){\makebox(0,0){\tiny $23$}}
  \put(144,127){\makebox(0,0){\tiny $0$}}
  \put(34,151){\makebox(0,0){\tiny $p^2$}}
  \put(78,151){\makebox(0,0){\tiny $p$}}
  \put(122,151){\makebox(0,0){\tiny $p$}}
  \put(168,151){\makebox(0,0){\tiny $1$}}
  \put(103,57){\makebox(0,0){\scriptsize $H_c^{-(2i-1)}=R/23R,\; H_c^{-2i}=R[23]$}}
  \put(103,30){\makebox(0,0){\scriptsize $\nu=1$: norm $=23=0$, yet $H_c^{-k}\ne 0$}}
  \put(313,180){\makebox(0,0){\scriptsize\bfseries Artin--Schreier Base Change}}
  \put(258,158){\makebox(0,0){\tiny $t^p - t = x$}}
  \put(323,113){\makebox(0,0){\tiny $e_0$}}
  \put(312,96){\makebox(0,0){\tiny $x=0$}}
  \put(386,98){\makebox(0,0){\tiny $\A^1_x$}}
  \put(313,79){\makebox(0,0){\scriptsize Small \'etale $s_0^*\cE$: monic bound $d$}}
  \put(313,65){\makebox(0,0){\tiny $p>d \implies \F_p$-invariant (misses $e_0$)}}
  \put(313,39){\makebox(0,0){\scriptsize Pro-\'etale $s_0^*\sfV = s_0^*j_*j^*$: $\lim_J \pi_p$}}
  \put(313,25){\makebox(0,0){\tiny recovers $e_0$ at all $p$; kills $Z_\Q$}}
\end{picture}
\caption{Left: the periodic complex computing $H_c^\bullet(B\mu_{23}, R)$ at closing height $22$ with Frobenius multipliers $p^i \bmod 23$, showing that a vanishing degree-$0$ norm misses infinitely many nonzero degrees. Right: for $t^p - t = x$, small \'etale pullback imposes a uniform monic degree bound $d$ excluding $e_0$, whereas pro-\'etale completion $\sfV_X = j_* j^* \nu_Z^* \cE_X$ combines all covers $\pi_p$ into one weakly \'etale cover and recovers $e_0$ at every prime.}
\label{fig:degrees-and-basechange}
\end{figure}

\subsection{Exactness and arbitrary base change for pro-\'etale $j_*$ on disjoint clopens}
\label{subsec:proetale-bc}

On the small pro-\'etale site~\cite{BS15,Stacks}, combining weakly \'etale covers simultaneously across infinitely many disjoint clopens restores exact base change.

\begin{theorem}[Pro-\'etale direct image on disjoint clopens]
\label{thm:proetale-bc}
Let $Z$ be any scheme, let $(Z_i)_{i \in I}$ be a small family of pairwise disjoint clopen subschemes of $Z$, and let $j : U = \coprod_{i \in I} Z_i \hookrightarrow Z$ be the open immersion. For any morphism of schemes $g : Y \to Z$ (with base change $j' : U' \hookrightarrow Y$, $g' : U' \to U$) and any constant coefficient ring $R$, on small pro-\'etale sheaves of $R$-modules:
\begin{equation}
  j_* \text{ is exact}, \qquad \text{and} \qquad
  g^* j_* F \xrightarrow{\,\sim\,} j'_* (g')^* F.
  \label{eq:proetale-bc}
\end{equation}
Consequently, $Rj_* = j_*$ is fully faithful on the unbounded derived category $D_{\proet}(U, R)$, and~\eqref{eq:proetale-bc} holds on unbounded complexes with no cohomological dimension hypothesis.
\end{theorem}

\begin{proof}
The key geometric input is simultaneous refinement: given any affine $A$ over $Z$ and affine weakly \'etale morphisms $B_i \to A_i = A \times_Z Z_i$ ($i \in I$), form the inverse limit of affine schemes over finite subsets $J \subset I$,
\begin{equation}
  B = \varprojlim_{J \subset I \text{ finite}} \left( \coprod_{i \in J} B_i \;\amalg\; \Bigl(A \setminus \bigcup_{i \in J} A_i\Bigr) \right).
  \label{eq:simultaneous-refinement}
\end{equation}
Because $\OO(B)$ is a filtered colimit of weakly \'etale $\OO(A)$-algebras, $B \to A$ is weakly \'etale by~\cite[Tag~092N]{Stacks}. Base change of~\eqref{eq:simultaneous-refinement} gives $B \times_A A_i \simeq B_i$ on every $A_i$ and the identity off $\bigcup_i A_i$; thus $B \to A$ is an affine faithfully flat weakly \'etale cover whenever every $B_i \to A_i$ is surjective, with no uniform bound on presentations. Moreover, a $Z$-morphism $C \to B$ over $A$ is equivalent to a family of $A_i$-morphisms $C \times_A A_i \to B_i$.

For exactness of $j_*$, note $(j_* F)(V) = \prod_{i \in I} F(V_i)$. Given an epimorphism $F_1 \twoheadrightarrow F_2$ on $U$ and a section over an affine $V \in Z_{\proet}$, lift locally on each $V_i$, refine each cover to a single affine weakly \'etale cover $V_i' \to V_i$~\cite[Tag~0988]{Stacks}, and assemble them via~\eqref{eq:simultaneous-refinement} into a single pro-\'etale cover $V' \to V$ lifting the whole tuple.

For the base-change isomorphism $g^* j_* F \to j'_* (g')^* F$, work over affine $Z$ and affine $V \in Y_{\proet}$ (recall that weakly \'etale morphisms are stable under composition, base change, and diagonals~\cite[Tag~094N]{Stacks}, so the category of affine weakly \'etale neighbourhoods $V \to A$ over $Z$ is filtered).
\begin{itemize}
\item \emph{Surjectivity:} A section of $j'_*(g')^* F$ on $V$ is represented on each $V_i$, after refining to a single affine weakly \'etale cover $V_i' \to V_i$, by a map $V_i' \to A_i$ into an affine weakly \'etale $A_i \to Z_i$ and a section $u_i \in F(A_i)$. Applying~\eqref{eq:simultaneous-refinement} separately to $\{V_i'\}$ over $V$ and $\{A_i\}$ over $Z$ produces a cover $V' \to V$, an affine weakly \'etale $A \to Z$, a compatible map $V' \to A$, and $(u_i) \in (j_* F)(A)$ pulling back to the given section over $V'$.
\item \emph{Injectivity:} If $(u_i) \in (j_* F)(A)$ pulled back along $V \to A$ vanishes in $j'_*(g')^* F(V)$, then for each $i$ there is an affine weakly \'etale cover $V_i' \to V_i$ mapping into a weakly \'etale refinement $A_i' \to A_i$ on which $u_i|_{A_i'} = 0$. Applying~\eqref{eq:simultaneous-refinement} to $\{V_i'\}$ over $V$ and to $\{A_i'\}$ over the \emph{original} $A$ gives a compatible refinement $V' \to A'$ over $V \to A$ on which $(u_i) = 0$.
\end{itemize}
Since both $j^*$ and $j_*$ are exact with $j^* j_* = \id$, the adjunction and~\eqref{eq:proetale-bc} extend verbatim to unbounded derived categories.
\end{proof}

\subsection{Pro-\'etale completion $\sfV_X(K)$ and the exact boundary with $\cC_{\mathrm f}$ and $\cE_X$}
\label{subsec:proetale-completion}

Return to $Z = X_W$, let $\nu_Z : Z_{\proet} \to Z_{\et}$ be the morphism of topoi, let $j : U = \coprod_{p \nmid N} X_p \hookrightarrow Z$ be the open union of all positive clopen fibres, and let $\epsilon_n$ be the clopen projector where $n!$ vanishes on $W$. Define the \emph{pro-\'etale completion} of the ordinary realization~\eqref{eq:EX} by
\begin{equation}
  \sfV_X(K) = R\varprojlim_{n \ge 1} \epsilon_n \nu_Z^* \cE_X(K)
  \;\simeq\; j_* j^* \nu_Z^* \cE_X(K).
  \label{eq:proetale-completion}
\end{equation}

\begin{theorem}[Unrestricted compact base change and descent for $\sfV_X(K)$]
\label{thm:proetale-completion}
\leavevmode
\begin{enumerate}
\item \emph{(Unrestricted base change.)} For \emph{any} morphism of parameter schemes $f : X' \to X$ (including maps to singular supports, collisions, nonreduced, or nonnoetherian schemes) with $\tilde f : X'_W \to X_W$, the arithmetic base-change map is an equivalence of unbounded complexes:
\begin{equation}
  \tilde f^* \sfV_X(K) \xrightarrow{\,\sim\,} \sfV_{X'}(\widehat f^* K).
  \label{eq:VX-bc}
\end{equation}
In the Artin--Schreier example~\eqref{eq:AS-cover}, combining the covers $\pi_p : t^p - t = x$ via~\eqref{eq:simultaneous-refinement} gives $\Gamma(W_{\proet}, s_0^* \cH^0 \sfV_{\A^1}(K)) = \prod_p R[\F_p]$, recovering the marked vector $e_0$ at every prime $p$.
\item \emph{(Effective flat descent.)} The full subcategory of $j_*$-complete pro-\'etale complexes on $Z$ whose restriction to each $X_p$ has \'etale cohomology sheaves is equivalent to $\prod_{p \nmid N} \cD_{\et}^{\lc}(X_p, R)$ (left-completed \'etale derived categories~\cite[Proposition~5.3.2]{BS15}), and therefore satisfies effective descent for all faithfully flat quasi-compact covers (indeed universal submersions~\cite[Theorem~5.7]{HS23}) with no cohomological dimension bound.
\item \emph{(Essential caveats---loss of $Z_\Q$ and arbitrary prime families.)}
\begin{itemize}
\item Direct pro-\'etale restriction of $\sfV_X(K)$ to $Z_\Q$ is \emph{zero} (since $U \times_Z Z_\Q = \emptyset$). By contrast, its small \'etale pushforward $R\nu_{Z*} \sfV_X(K) \simeq Rj_{\et *}(j_{\et}^* \cE_X(K))$ receives $\cE_X(K)$ and still detects constructible inputs at horizontal points when $X/S$ is of finite presentation.
\item The abstract completed category $\im(j_*) \simeq \prod_p D_{\proet}(X_p, R)$ imposes \emph{no} arithmetic relation across primes: arbitrary unrelated prime families and arbitrary prime-tuple endomorphisms exist in $\im(j_*)$. Thus the common arithmetic origin and countability constraints belong strictly to the direct definable-bar realization $\cC_{\mathrm f}$ (and $F_0\cC$) \emph{before} pro-\'etale completion.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
The identification $R\lim_n \epsilon_n N \simeq j_* j^* N$ follows by testing maps from any complex against the product over the disjoint clopens $X_p$ ($p \le n$). Applying Theorem~\ref{thm:proetale-bc} together with the prime-fibre equivalence~\eqref{eq:EX-prime} and naturality of $\nu^*$ yields~\eqref{eq:VX-bc} immediately. For~(2),~\cite[Proposition~5.3.2]{BS15} identifies pro-\'etale complexes on $X_p$ with \'etale cohomology sheaves with $\cD_{\et}^{\lc}(X_p, R)$, and~\cite[Theorem~5.7]{HS23} supplies submersion descent on each factor, hence on their product. The two caveats in~(3) follow directly from~\eqref{eq:proetale-bc} (with empty open on $Z_\Q$) and full faithfulness of $j_*$.
\end{proof}

\section{Connected Integral Covers, End-Chart Calculation, and Supporting Formulas}
\label{sec:supporting}

\secguide{To situate our main theorems within the broader rank-two realization program without overstating what is proved in full here, we record the exact scope, hypotheses, and caveats of three companion constructions: connected integral cover towers, integer-flat end-chart recovery, and integral spherical/Eichler--Shimura identities.}

\subsection{Connected integral frame models, single-prime changes, and lift covers}
\label{subsec:connected-covers}

In the companion integral-cover constructions of the rank-two program, the finite stages of $W$ are lifted to $C_m = B/T^m$ and embedded via Laurent evaluation $\epsilon : B[X_{u,n} : n \in \Z][1/T] \to F[1/T]$ ($X_{u,n} \mapsto \tau^n u$), inverting squared frame-matrix determinants to produce connected integral domains $H(I)$ with $H(I)/p^m = \Z/p^m$ and connected finite \'etale frame towers $P_I$ over $V_I = V(T) \subset \Spec H(I)$. Three precise structural points and caveats govern these models:

\begin{enumerate}
\item \emph{Separation trade-off.} An integral model keeping the literal finite-stage equations at all orders $T^m$ cannot be $T$-adically separated (otherwise the base shift, trivial mod every $T^m$, would be the identity, contradicting differing cyclotomic powers at distinct primes on a connected base). Achieving $T$-adic separation requires perturbing the rational fibres by fresh variables $T \sum_l (g b_l) Z_{k_l,0}$ (keeping all $p^m$ reductions unchanged while adding rational normal directions on the Cartier divisor).
\item \emph{Intrinsic lift-cover exhaustion.} In the Galois category $\FEt_s$ of all finite \'etale morphisms carrying a simultaneous lift satisfying~\eqref{eq:lift-congruence}, the universal scalar base $\mathfrak B = \Spec B_0$, one-slot frame base $\mathcal B$, and $I$-slot moving base $Y_I$ (with single-prime lift automorphisms $S_{e_q}$ defined over $J = C(\Omega, \Z)$) satisfy
\[
  \pi_1^s(\mathfrak B) = 1, \qquad
  \pi_1^s(\mathcal B) = \Pi, \qquad
  \pi_1^s(Y_I) \xrightarrow{\,\sim\,} \Pi^I
\]
(proved by moving any finite variable list off itself via the simultaneous shift and descending to $\mathfrak B$). \emph{Scope caveats:} forgetting the lift changes the cover problem completely; an open invariant under the simultaneous shift need not be invariant under a single-prime shift $S_{e_q}$ (distinct generic positions can collide after shifting one prime alone); and closed repetition on integer-flat tests requires a \emph{saturated} quotient removing torsion, because unsaturated reduction differs already at $p = 7$ where the Witt positions $7$ and $14$ have identical mod-$7$ translates but distinct divided corrections $1$ and $2$.
\item \emph{Necessity of $M$ and $W$.} Any ordinary scheme $Y/S$ realizing the normalized framed point by inverse image on every prime fibre with all level maps forces each prime fibre to be clopen in the reduced closure $Z$ (using the length-$23$ level $z \sum_{j=0}^{22} p^j z^{22-j} = 0$, of index $p^{88}$ at $p$ and divisible by a unit of order $23$ elsewhere), ruling out any noetherian $Y$ meeting infinitely many primes and inducing canonical maps $Z \to M$ and $Z^F \to W$.
\end{enumerate}

\subsection{Integer-flat end-chart calculation and singular Witt lifting}
\label{subsec:end-charts}

A second, localization-free derivation of the compact comparison~\eqref{eq:compact-comparison} replaces the mixed bar with ordinary \'etale complexes on integer-flat free lift algebras $J_U^0$ of smooth affine charts $U_i \to B_i$ of the independent cut stacks $B = \prod_i B_i$ (of relative dimension $d = \sum d_i$): modulo $T$, $(J_U^0)_p \simeq (\prod_i U_{i,p})^{\perf}$, and evaluating
\[
  Q_K(L) = \varprojlim_{U \in \cI^{\op}} Rr_{U*} \bigl[e_{U,k}^* K, \, r_U^* L(d)[2d]\bigr],
  \qquad
  \mathcal P_k(K) = \int_{L \in \cD} [Q_K(L_Z), L_Z]
\]
recovers $Rt_! \gamma_k^* K_p$ on every prime fibre by smooth descent and perfection invariance, with forward shift scaling factor $\chi^{-\sum_i d_i m_i}$. Crucially, this lifts only the smooth \emph{integration ends}, not points of an arbitrary singular support (e.g.\ $z^2 = p_0$ at $p_0$). Separately, for fixed finite-type scheme arrows $a, b : C \to X$ over an arithmetic open, stratification and generic smoothness show that outside one finite set of primes independent of $r \ge 1$, every geometric solution of $b(z) = F_p^r a(z)$ over an algebraically closed field $k$ lifts to a Witt solution $b(\tilde z) = \varphi^r a(\tilde z)$ over $W(k)$ when all variables lift simultaneously.

\subsection{Integral tensor labels, spherical relations, and Eichler--Shimura (conditional summary)}
\label{subsec:spherical-ES}

\emph{Conditional on the mixed compact comparison and smooth adjunction in the invertible-torsion regime $R = \Z/23^\nu\Z$ (and derived complete $\Z_{23}$)}, the companion operator calculus establishes:
\begin{itemize}
\item \emph{Integral tensor labels:} Starting from the lower elementary change $V$ (with $R[1]$) and central lowering $D$ (with $R(-1)$), the maps $p : V * V \to D$ and $j : D \to V * V$ satisfy $p j = -2$, extending uniquely across the codimension-$2$ diagonal to $1 + j p$; a single bounded word resolution over $\Z_{23}$ generates all free algebraic labels without inverting factorials or eigenvalues.
\item \emph{Spherical Hecke relations before choosing a prime:} Using the cyclotomic operator $\chi_\nu = \sum_{a \in (\Z/23^\nu)^\times} a \, \epsilon_a$ (which computes $P^* c_1 = \chi c_1$ on $\PP^1$ via simplicial $n$th-root transition resolutions), an orbit of length $e$ under $P^d$ has $L = \chi^{de}$ and satisfies
\[
  T^2 = T_2 + (1 + L) Z, \qquad T_r T = T_{r+1} + L Z T_{r-1} \quad (r > 1),
\]
with filtered-coevaluation character substitution (where a degree-$n$ word on an $e$-orbit contributes $(-1)^{en + (e-1)n} = (-1)^n$, avoiding division by $e$).
\item \emph{Integral Eichler--Shimura relation:} On a retained leg carrying a free label $W$ of rank $m$, with full circuit $F_W$ and auxiliary spherical trace $S_X$, the denominator-free exterior-power identity
\[
  \sum_{i=0}^m (-1)^i F_W^i S_{\wedge^{m-i} W} = 0
\]
(in particular $F_V^2 - S_V F_V + S_{\det V} = 0$) follows recursively from $Q_i = S_{\wedge^i W} - F_W Q_{i-1}$ ($Q_0 = 1$, $Q_m = 0$).
\end{itemize}
Note that the projective-line trace and tower descent in this calculus strictly require invertible torsion (e.g.\ $\ell = 23$ inverted on $S$, using cohomological dimension bounds for finite lisse sheaves on arithmetic opens~\cite[II, Proposition~2.9, Lemma~3.12]{Mil06}); they are \emph{not} claimed in regime~(3) when the residue characteristic divides the coefficient modulus.

\section{Formal Verification Scope, Unresolved Gaps, and Open Questions}
\label{sec:formal-gaps}

\secguide{We document precisely what the ten Rocq~9.3.1 files and finite Python scripts check---and what they do not check---and we list the main unresolved gaps and open problems.}

\subsection{Exact scope of the partial Rocq checks}

A suite of ten Rocq~9.3.1 files (\texttt{reports/formal/}) compiles cleanly with zero added axioms and passes \texttt{rocq check -silent -o} across $57$ assumption reports. Table~\ref{tab:rocq-scope} lists the exact mathematical scope of each file alongside the unformalized geometric inputs that remain ordinary manuscript proofs.

\begin{table}[t]
\centering
\caption{Exact scope of the ten Rocq~9.3.1 algebraic checks versus unformalized manuscript arguments.}
\label{tab:rocq-scope}
{\footnotesize
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Rocq file} & \textbf{Formally checked (algebraic)} & \textbf{Unformalized geometric / derived input} \\
\midrule
\texttt{MixedFrames.v} & Semilinear cocycle $g_{02} = g_{12} P^n(g_{01})$, trivialization changes, untwisted criterion & Construction of frame transports on $\cE$ (\S\ref{subsec:semilinear-cocycle}). \\
\noalign{\vskip 2pt}
\texttt{FrameAction.v} & Orbit recovery, equivariant uniqueness, faithfulness given class-function separation (for sets/groups) & Linearization, condensed/sheaf orbit coalgebra, $\Q(\zeta_{23^r}, 23^{1/23^r})$ proof (\S\ref{subsec:orbit-coalgebra}, Proposition~\ref{prop:faithfulness}). \\
\noalign{\vskip 2pt}
\texttt{GeometricScalars.v} & Finite dependence from axiomatized ultralimit rules; diagonal obstruction under countability & Construction of lift site $\cE$, forgetting supports, probe separation, Hrushovski counting (\S\ref{subsec:geometric-filtration}). \\
\noalign{\vskip 2pt}
\texttt{BarContraction.v} & Alternating boundary, $d^2 = 0$, augmentation, contraction for an ordinary category \& set functor & Enhanced $\infty$-categorical bar, derived tensor products, \'etale sheafification (\S\ref{sec:comparison}). \\
\noalign{\vskip 2pt}
\texttt{CartierRecovery.v} & Quotient congruence equality, all-order lifting, separation from injective evaluation & Construction of $B, M, W$, flatness, and first-order generators (\S\ref{subsec:ordinary-realization}, \S\ref{subsec:connected-covers}). \\
\noalign{\vskip 2pt}
\texttt{FiniteTorsor.v} & Two-sided matrix inverse, unique invariant expansion for finite enumerations & Translate matrix determinant inversion and finite \'etale torsor passage (\S\ref{subsec:connected-covers}). \\
\noalign{\vskip 2pt}
\texttt{CollisionFrames.v} & Diagonal stabilizer, comparison tables, triple cocycle law for arbitrary groups & Construction of collision schemes and monodromy computation (\S\ref{subsec:connected-covers}). \\
\noalign{\vskip 2pt}
\texttt{ShiftDescent.v} & Action factorization over independent group pairs assuming quotient sections & Generic variable-shifting and normality descent for $\pi_1^s(Y_I) \cong \Pi^I$ (\S\ref{subsec:connected-covers}). \\
\noalign{\vskip 2pt}
\texttt{SeparatedOrders.v} & All-order representatives modulo $p^m$, congruence intersection, separation & Construction of rational blowup algebra $G$ and smoothness (\S\ref{subsec:connected-covers}). \\
\noalign{\vskip 2pt}
\texttt{PrimeClosure.v} & Base-$p$ digit separation of exponent tables, induction on $\bigcap_p p^m H = T^m H$ & Order-one geometric nonvanishing via norms, Witt points, and Chebotarev (\S\ref{subsec:connected-covers}). \\
\bottomrule
\end{tabularx}}
\end{table}

Complementary finite Python scripts verify concrete numerical instances (including the $46{,}656$ semilinear versus $38{,}880$ failing untwisted frame composites on $\GL_2(\F_2)$, the periodic $B\mu_{23}$ differentials for every residue $1 \le a \le 22$, the ordered-root ring of $x^3 - x - 1$, and the $|\GL_2(\F_p)|$ congruences). Neither the Rocq files nor the scripts certify the full geometric proof; in particular, \emph{none} of the definable right-leg bar proofs of Section~\ref{subsec:definable-bar}--\ref{subsec:proof-B} or the pro-\'etale descent arguments of Section~\ref{sec:ordinary-proetale} are formalized in Rocq.

\subsection{Remaining gaps and open questions}
\label{subsec:open-gaps}

We close by isolating five concrete items that remain open or require independent refereeing:

\begin{enumerate}
\item \textbf{Independent refereeing of the post-review repairs and enhanced coherences.} The two proofs of Theorem~\ref{thm:definable-bar} and the matrix-entry countability theorem (Theorem~\ref{thm:matrix-countability}) rely on enhanced homotopy-colimit pairings, simplicial grid subdivisions, and derived tensor--Hom adjunctions on $\cB_U^{\mathrm{sep}}$. An independent external audit of these higher-coherence identifications---together with the enhanced bar and compact-comparison coherences imported from~\cite{LZ12}---is still required.
\item \textbf{Exact image of $\cH^0\cC_{\mathrm f}(\mathbf 1)(S)$ without the geometric filtration.} Theorem~\ref{thm:definable-bar} proves that the residue image of the unfiltered definable-bar unit $\cH^0\cC_{\mathrm f}(\mathbf 1)(S)$ is countable, and Proof~B represents it by finite sums~\eqref{eq:BX-sum} using an auxiliary well-order $\prec$ whose final sum is order-independent. Determining whether the unfiltered image equals the exact Frobenius class-function ring~\eqref{eq:exact-scalar-ring} (without passing to $F_0\cC$) remains open.
\item \textbf{Interaction of $\cC_{\mathrm f}$ with subsequent localizations.} We proved countability strictly in the direct definable bar $\cC_{\mathrm f}$ (and at step zero of $F_n\cC$). Whether natural localizations needed for smooth adjunction or nonfinite \'etale exceptional sums preserve a comparable arithmetic finiteness constraint is open; we know that pro-\'etale completion $j_* j^*$ does \emph{not}.
\item \textbf{Unrestricted weak closings.} All positive comparisons here require bounded rank-two modifications with positive total return height $d = \sum k_i > 0$ and representable finite-presentation relative geometry. Unrestricted weak closings without boundedness or representability lie outside our theorems.
\item \textbf{Intrinsic absolute period space and global Langlands reciprocity.} Nothing in this paper constructs a universal absolute period space over $\Spec \Z$ (the base $W$ is forced by the finite cap observations, not an intrinsic curve over $\F_1$), nor does the existence of the framed arithmetic realization establish global Langlands reciprocity for $\GL_2$ over number fields.
\end{enumerate}


\end{document}